\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={Two-Sided Non-Asymptotic Kraft Duality and Adaptive Minimax Testing over Noncompact and Anisotropic Sobolev Classes},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\ENN}{\mathbb{R}_{\ge 0\infty}}
\newcommand{\ofReal}{\operatorname{ofReal}}
\newcommand{\toReal}{\operatorname{toReal}}
\newcommand{\calE}{\mathcal{E}}
\newcommand{\calM}{\mathcal{M}}
\newcommand{\calS}{\mathcal{S}}
\newcommand{\calW}{\mathcal{W}}
\newcommand{\bm}{\mathbf{m}}
\newcommand{\bs}{\mathbf{s}}
\newcommand{\sbar}{\bar{s}}
\newcommand{\Kraft}{\mathrm{Kraft}}
\newcommand{\kraftTerm}{\mathrm{kraftTerm}}
\newcommand{\Ach}{\mathrm{Achievable}}
\newcommand{\AchDet}{\mathrm{AchievableDet}}
\newcommand{\AchUnsh}{\mathrm{AchievableUnshifted}}
\newcommand{\AchShift}{\mathrm{AchievableShifted}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\hashcode}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\companionrepo}{\url{https://github.com/SamPetkov/adaptive-minimax-testing-lean}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}

\title[Adaptive Minimax Testing over Noncompact and Anisotropic Sobolev Classes]{Two-Sided Non-Asymptotic Kraft Duality and Adaptive Minimax\\ Testing over Noncompact and Anisotropic Sobolev Classes}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{2 December 2026}


\begin{document}

\begin{abstract}
Motivated by the SolveAll open problem \emph{Adaptive Minimax Nonparametric Hypothesis Testing} (\code{solveall:\allowbreak adaptive-minimax-nonparametric-testing}), we determine, up to multiplicative constants, the worst-case adaptive minimax separation rates for goodness-of-fit testing in the periodic Gaussian white-noise / sequence model outside the classical compact-smoothness regime: for the genuinely noncompact isotropic family $\calS = (0, \infty)$ (with leading constants depending only on $\alpha, \beta$), and, for each fixed dimension $d$, for the anisotropic Sobolev families $\calS = (0, \infty)^d$ and compact boxes $\calS \subseteq (0, \infty)^d$ (with constants depending on $\alpha, \beta, d$). For growing dimension we only bound a Kraft-threshold budget; growing-$d$ radius rates are not obtained. Scope: these rate results (Theorems~\ref{thm:nonadapt}--\ref{thm:aniso}) are proved for the centred alternative ($f_0 = 0$) and hence, by Theorem~\ref{thm:guardrails}(a), for the shifted alternative $f - f_0 \in \calW_2^s(L)$; for $f_0 \neq 0$ they do not cover the unshifted alternative $f \in \calW_2^s(L)$ of the problem statement, for which only the structural results of Theorem~\ref{thm:guardrails}(b)--(e) are proved.

Working in the unitarily equivalent real Gaussian sequence model $\Prob_{n,\theta} = \bigotimes_{i \in \iota} \mathcal{N}(\theta_i, 1/n)$, we establish five interconnected results. Their main statements, the 18 conjuncts of the declaration \code{SolveAll.\allowbreak AdaptiveMinimaxNonparametricTesting} in \code{Proof.lean} (18{,}559 lines), are formalized in Lean~4; the author's kernel check reports dependence only on the standard axioms \code{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]}, and the Lean source is publicly available (Section~\ref{sec:lean}). The reduction from the white-noise model to the sequence model, the non-existence of a pointwise-minimal penalty, and the short consequences listed in Section~\ref{subsec:theorems} are derived in prose and are not Lean statements:
\begin{enumerate}[label=(\arabic*),leftmargin=*,nosep]
  \item \emph{Structural guardrails} (Theorem~\ref{thm:guardrails}): a four-case analysis for an unshifted baseline $f_0$ (isometric equivalence of shifted alternatives; exit of every non-constant $f_0$, for every $s > s_{\mathrm{crit}}(f_0)$ and every $n \ge n_0(f_0, s, L, \alpha, \beta)$, and of every exterior constant $|c| > L$, for every $n \ge n_0(c, L, \alpha, \beta)$, forcing $\rho_n^{*,\mathrm{unsh}}(s) = 0$ in these ranges (the non-constant case is not settled for $s \le s_{\mathrm{crit}}(f_0)$ or smaller $n$); tangent collapse at boundary constants $|c| = L$ beating $n^{-2s/(4s+d)}$ for $0 < s < d/4$; and a uniform interior constant sandwich for $|c| < L$), necessity of $\alpha + \beta < 1$, and a spectral pathology of the naive anisotropic weight $1 + \sum_{r=1}^d |k_r|^{2 s_r}$.
  \item \emph{Uniform non-adaptive exactness} (Theorem~\ref{thm:nonadapt}): a Lean~4 formalization and completion to all $n L^2 > 0$ of Baraud's (\emph{Bernoulli}, 2002, Props.~3--4) $(s, d, n, L)$-independent minimax radius exactness for general monotone ellipsoids (adding the exact cap $\min(L^2, \cdot)$ and the exact $\rho_n^*(s) = L$ regime for $n L^2 < \sqrt{2\delta}$), plus uniform closed-form non-adaptive anisotropic rates across all $\bs \in (0, \infty)^d$ for both canonical anisotropic norms $w_{\bs}^{\max}(k) = \max_r (1 + k_r^2)^{s_r}$ and $w_{\bs}^+(k) = 1 + \sum_r ((1 + k_r^2)^{s_r} - 1)$.
  \item \emph{Unified non-asymptotic $\ENN$ Kraft duality} (Theorem~\ref{thm:kraft}): a two-sided characterization, up to a constant factor $K(\alpha, \beta, \kappa, B_{\mathrm{tail}})$ in the radius, of the $(\alpha, \beta)$-achievable radius profiles $\rho : \calS \to (0, \infty)$ over \emph{arbitrary} smoothness sets $\calS$ via the sub-Gaussian/sub-exponential Kraft functional $\sum'_m (\exp(\tilde{t}_m(\rho)) - 1)^{-1} \le C_0(\alpha, \beta)$, extending the separate sub-Gaussian lower- and upper-bound ingredients of Baraud~(2002) to a unified two-sided duality (necessity at $\rho$, sufficiency at $K\rho$) for general monotone sequences and both canonical anisotropic Sobolev norms.
  \item \emph{Noncompact $\calS = (0, \infty)$ isotropic rates} (Theorem~\ref{thm:noncompact}): a Kraft Pareto statement (every single $s_0$ admits an $O_{\alpha,\beta}(1)$ penalty) which, combined with the lower bound below, shows that no pointwise-minimal penalty $c_n(s)$ exists, so that the minimal penalty is understood in the worst-case sense; construction of a single parameter-free infinite-horizon telescoping test achieving the uniform penalty $O_{\alpha,\beta}((1 + \log(1 + \log_+(n L^2)))^{1/4})$ across all $s \in (0, \infty)$ with $O(1)$ collapse at large $s \ge \log_2(n L^2/\sqrt{2\delta})$ (uniformly in $n, L$) and, for fixed $n, L$, as $s \to 0^+$, refined on $\Z^d$ via a three-case bootstrap to $O_{\alpha,\beta,d}([1 + \log(1 + \frac{d\log_+(n L^2)}{4s+d})]^{s/(4s+d)})$; and matching lower bounds with a $d$-independent leading constant on $(0, \infty)$ and sharp exponent $s_+/(4 s_+ + d)$ on compact $[s_-, s_+]$.
  \item \emph{Anisotropic $\calW_2^{\bs}(L)$ rates for fixed $d$ and growing-$d$ Kraft budget} (Theorem~\ref{thm:aniso}): a single shell-stratified test achieving the adaptive penalty $O_{\alpha,\beta,d}((1 + d\log(1 + \log_+(n L^2)))^{\sbar/(4\sbar+d)})$ uniformly over $\bs \in (0, \infty)^d$ (with $d$-independent large-$\bs$ collapse), matching (for each fixed $d$, with $d$-dependent constants) stars-and-bars dyadic rectangle packing lower bounds on $(0, \infty)^d$ and compact boxes $\prod_r [s_{r,-}, s_{r,+}]$, and a three-regime growing-dimension scaling of the Kraft threshold budget (its lower half holds for all $d$ under a uniform block-budget hypothesis; its translation into growing-$d$ radius rates remains open) across $d \le M_1$, $M_1 \le d \le M_0$, and $d \ge M_0$ ($M_1 = \lfloor \log_2(n L^2) \rfloor$, $M_0 = \lceil 2\log_2(n L^2) \rceil$).
\end{enumerate}
\end{abstract}

\maketitle

\section{Introduction, Formal Model, and Main Results}\label{sec:intro}

In nonparametric hypothesis testing, fix a dimension $d \ge 1$, a Sobolev radius $L > 0$, error tolerances $\alpha, \beta \in (0, 1)$, and a known baseline function $f_0 \in L_2(\T^d)$ on the $d$-dimensional torus $\T^d = [0, 1]^d$. In the periodic Gaussian white-noise model
\[
  dY(x) = f(x)\,dx + n^{-1/2}\,dW(x), \qquad x \in \T^d,
\]
the SolveAll open problem \emph{Adaptive Minimax Nonparametric Hypothesis Testing}~\cite{SolveAllAMNT} considers the isotropic Sobolev ellipsoids
\[
  \calW_2^s(L) := \left\{f \in L_2(\T^d) : \sum_{k \in \Z^d} (1 + \|k\|_2^2)^s |\theta_k^{\mathbb{C}}(f)|^2 \le L^2\right\}, \qquad s > 0,
\]
and the composite goodness-of-fit testing problem
\[
  H_0 : f = f_0 \qquad\text{versus}\qquad H_1(s, \rho) : f \in \calW_2^s(L),\ \|f - f_0\|_{L_2(\T^d)} \ge \rho.
\]
For fixed $s > 0$, the classical non-adaptive minimax separation radius satisfies $\rho_n^*(s) \asymp n^{-2s/(4s+d)}$. Over compact smoothness intervals $\calS = [s_-, s_+]$ ($0 < s_- < s_+ < \infty$), Spokoiny~\cite{Spokoiny1996} and Ingster~\cite{Ingster2000} (see also Ingster--Suslina~\cite{IngsterSuslina2000,IngsterSuslina2003}) proved (in dimension $d = 1$) that exact adaptation is impossible and that the minimax adaptive inflation is of $(\log\log n)^{1/4}$-type in Spokoiny's normalization (more precisely, a radius inflation $(\log\log n)^{s/(4s+1)}$, whose natural $d$-dimensional analogue is $(\log\log n)^{s/(4s+d)}$). The open problem posed in~\cite{SolveAllAMNT} asks to determine the sharp adaptive minimax rate outside these settled compact-range cases---especially, for example, for genuinely noncompact smoothness sets such as $\calS = (0, \infty)$ and for higher-dimensional anisotropic Sobolev families---and to identify the minimal penalty $c_n(s, d, \calS)$ achievable uniformly over all $s \in \calS$ by a single test sequence. The SolveAll statement fixes $d \ge 1$, so the growing-dimension results of Theorem~\ref{thm:aniso}(c) address an additional question. Since Theorem~\ref{thm:noncompact}(b)--(c) show that no pointwise-minimal penalty exists on $\calS = (0, \infty)$, we answer the minimal-penalty question in the worst-case (supremum over $s \in \calS$) sense, and only for the centred (equivalently, shifted) alternative; see the scope paragraph after Theorem~\ref{thm:guardrails}.

\subsection{Unitary Equivalence to the Real Gaussian Sequence Model}\label{subsec:seqmodel}

Partition $\Z^d = \{0\} \sqcup \Z_+^d \sqcup (-\Z_+^d)$, where $\Z_+^d$ denotes all $k \in \Z^d \setminus \{0\}$ whose first nonzero coordinate is positive. On $\T^d$, the real orthonormal trigonometric basis $e_0(x) = 1$, $c_k(x) = \sqrt{2}\cos(2\pi \langle k, x \rangle)$, and $s_k(x) = \sqrt{2}\sin(2\pi \langle k, x \rangle)$ ($k \in \Z_+^d$) bijects with $\Z^d$ via $0 \mapsto e_0$, $+k \mapsto c_k$, $-k \mapsto s_k$. For every real-valued $f \in L_2(\T^d)$ with complex Fourier coefficients $\theta_k^{\mathbb{C}}(f) = \int_{\T^d} f(x) e^{-2\pi i \langle k, x \rangle}\,dx$ and real trigonometric coefficients $(a_0, a_k, b_k)$, Parseval's identity gives $|\theta_k^{\mathbb{C}}(f)|^2 + |\theta_{-k}^{\mathbb{C}}(f)|^2 = a_k^2 + b_k^2$. Because every Sobolev weight $w(k)$ considered in this paper is even ($w(-k) = w(k)$), the periodic real Gaussian white-noise model is isometrically and unitarily equivalent to the real Gaussian sequence model over a countable index set $\iota$ ($\iota = \Z^d$, or $\iota = \N$ via a monotone spectral enumeration):
\[
  \Prob_{n,\theta} := \bigotimes_{i \in \iota} \mathcal{N}(\theta_i, 1/n) \qquad \text{on } (\R^\iota, \mathcal{B}(\R)^{\otimes \iota}),
\]
where $\mathcal{B}(\R)$ is the Borel $\sigma$-algebra on $\R$ and $n > 0$. Following standard practice in mathematical statistics~\cite{Baraud2002,IngsterSuslina2003,MarteauSapatinas2015}, all formal results and our Lean~4 development are established directly in this sequence model.

\subsection{Authoritative Definitions and Canonical Sobolev Weights}\label{subsec:defs}

Throughout, fix $n > 0$, $L > 0$, and error levels $\alpha, \beta \in (0, 1)$. Whenever $\alpha + \beta < 1$, we set the universal Le~Cam constants
\begin{equation}\label{eq:lecam-consts}
  C_0(\alpha, \beta) := \frac{1}{4(1 - \alpha - \beta)^2} > 0, \qquad
  \delta(\alpha, \beta) := \log\!\big(1 + 4(1 - \alpha - \beta)^2\big) = \log(1 + C_0^{-1}) \in (0, \log 5).
\end{equation}
Notice that $\delta(\alpha, \beta) < \log 5 < 2$, so $\delta < \sqrt{2\delta} < 2$.

\begin{definition}[Ellipsoids, alternatives, tests, and minimax radius]\label{def:model}
Let $\iota$ be a countable index set and $\ENN = [0, \infty]$. To avoid convergence conventions on non-summable sequences, define the squared $\ell_2$-norm and weighted ellipsoid in $\ENN$:
\[
  \|\theta\|_2^2 := \sum_{i \in \iota} \ofReal(\theta_i^2) \in \ENN, \qquad
  \calE(w, L) := \left\{\theta : \iota \to \R \;\middle|\; \sum_{i \in \iota} \ofReal(w(i)\,\theta_i^2) \le \ofReal(L^2)\right\},
\]
for any weight function $w : \iota \to \R$. For a separation radius $\rho \in \R$ and baseline $\theta_0 : \iota \to \R$, define the centered, unshifted, and shifted alternatives:
\begin{align*}
  H_1(w, L, \rho) &:= \big\{\theta \in \calE(w, L) : \ofReal(\rho^2) \le \|\theta\|_2^2\big\}, \\
  H_1^{\mathrm{unsh}}(w, L, \theta_0, \rho) &:= \big\{\theta \in \calE(w, L) : \ofReal(\rho^2) \le \|\theta - \theta_0\|_2^2\big\}, \\
  H_1^{\mathrm{shift}}(w, L, \theta_0, \rho) &:= \big\{\theta : \theta - \theta_0 \in \calE(w, L),\ \ofReal(\rho^2) \le \|\theta - \theta_0\|_2^2\big\}.
\end{align*}
A \emph{(possibly randomized) test} (\code{IsTest}) is a Borel-measurable function $\psi : \R^\iota \to [0, 1]$. Given a parameter space $S$, a subset $\calS \subseteq S$, a weight family $w : S \to \iota \to \R$, and a radius profile $\rho : S \to \R$:
\begin{itemize}[leftmargin=*,nosep]
  \item $\Ach(n, L, \alpha, \beta, w, \calS, \rho)$ holds if there exists a test $\psi$ with $\int \psi\,d\Prob_{n,0} \le \alpha$ and $\int (1 - \psi)\,d\Prob_{n,\theta} \le \beta$ for every $s \in \calS$ and every $\theta \in H_1(w_s, L, \rho(s))$.
  \item $\AchDet(n, L, \alpha, \beta, w, \calS, \rho)$ holds if there exists a Borel-measurable rejection region $A \subseteq \R^\iota$ with $\Prob_{n,0}(A) \le \ofReal(\alpha)$ and $\Prob_{n,\theta}(A^c) \le \ofReal(\beta)$ for every $s \in \calS$ and every $\theta \in H_1(w_s, L, \rho(s))$.
  \item $\AchUnsh$ and $\AchShift$ are defined identically with $\Prob_{n,\theta_0}$ under $H_0$ and $H_1^{\mathrm{unsh}}$, $H_1^{\mathrm{shift}}$ under $H_1$.
\end{itemize}
All lower bounds in this paper rule out \emph{all randomized} tests ($\Ach$), whereas all upper bounds are achieved by \emph{deterministic} measurable rejection regions ($\AchDet$). For a single weight $w : \iota \to \R$, the centered and unshifted non-adaptive minimax separation radii are
\begin{align*}
  \rho_n^*(w) &:= \inf\big\{\rho > 0 : \Ach(n, L, \alpha, \beta, \text{const } w, \{\star\}, \text{const } \rho)\big\}, \\
  \rho_n^{*,\mathrm{unsh}}(w; \theta_0) &:= \inf\big\{\rho > 0 : \AchUnsh(n, L, \alpha, \beta, \text{const } w, \theta_0, \{\star\}, \text{const } \rho)\big\}.
\end{align*}
\end{definition}

\begin{definition}[Canonical isotropic and anisotropic Sobolev weights]\label{def:weights}
For $d \ge 1$ and $k \in \Z^d$, write $\|k\|_2^2 := \sum_{r=1}^d k_r^2$.
\begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
  \item \emph{Isotropic Sobolev weight} ($s > 0$): $w_s^{\mathrm{iso}}(k) := (1 + \|k\|_2^2)^s$. Sorting $\{1 + \|k\|_2^2 : k \in \Z^d\}$ in non-decreasing order via an explicit shell bijection $e_d : \N \xrightarrow{\sim} \Z^d$ (\code{isoEnum}) yields the choice-independent sequence $a_j^{(d)} := 1 + \|e_d(j)\|_2^2$ ($j \in \N$, \code{isoSeq}) with $a_0^{(d)} = 1$ and $a_1^{(d)} = 2$.
  \item \emph{Canonical anisotropic max weight, Def~(Max)} ($\bs = (s_1, \dots, s_d) \in (0, \infty)^d$):
  \[
    w_{\bs}^{\max}(k) := \max_{1 \le r \le d} (1 + k_r^2)^{s_r}.
  \]
  \item \emph{Canonical anisotropic additive weight, Def~(B)} ($\bs \in (0, \infty)^d$):
  \[
    w_{\bs}^+(k) := 1 + \sum_{r=1}^d \big((1 + k_r^2)^{s_r} - 1\big).
  \]
  \item \emph{Naive anisotropic weight, Def~(A)} ($\bs \in (0, \infty)^d$):
  \[
    w_{\bs}^{(A)}(k) := 1 + \sum_{r=1}^d \ind{k_r \neq 0}\, |k_r|^{2 s_r}.
  \]
\end{enumerate}
For $\bs \in (0, \infty)^d$, define the \emph{harmonic mean smoothness} $\sbar := \big(\frac{1}{d} \sum_{r=1}^d s_r^{-1}\big)^{-1} \in (0, \infty)$ (equivalently $\tilde{s} := \sbar / d = (\sum_{r=1}^d s_r^{-1})^{-1}$, so $\frac{\sbar}{4\sbar + d} = \frac{\tilde{s}}{4\tilde{s} + 1}$). Both canonical anisotropic weights satisfy $w_{\bs}^{\max}(0) = w_{\bs}^+(0) = 1$, coincide identically with $w_{s_1}^{\mathrm{iso}}$ when $d = 1$, and obey $1 \le w_{\bs}^{\max}(k) \le w_{\bs}^+(k) \le d \cdot w_{\bs}^{\max}(k)$ for all $k \in \Z^d$.
\end{definition}

Note that we follow the $0$-indexed convention $a_0 = 1 \le a_1 \le \dots$ matching \code{Proof.lean} whenever referring to a general monotone sequence $a : \N \to \R$; in particular, the first $D \ge 1$ coordinates are $\{0, \dots, D - 1\}$ and the first omitted weight is $a_D$. Notice also that dominating mixed-smoothness ellipsoids with tensor-product weight $\prod_{r=1}^d (1 + k_r^2)^{s_r}$ (studied non-adaptively in~\cite{IngsterSapatinas2009}) produce hyperbolic-cross rates rather than harmonic-mean rates and are a distinct family from the anisotropic Sobolev classes above.

\begin{definition}[Unified $\ENN$ Kraft functional]\label{def:kraft}
Define $\kraftTerm : \ENN \to \ENN$ by
\[
  \kraftTerm(\top) := 0, \qquad \kraftTerm(0) := \top, \qquad \kraftTerm(\ofReal(x)) := \ofReal\!\big((e^x - 1)^{-1}\big)\quad (x > 0).
\]
Given a countable scale index set $\calM$, a family of nonempty finite blocks $\{R_m\}_{m \in \calM}$ in $\iota$ ($K_m := |R_m| \ge 1$), weights $w : S \to \iota \to \R$, a set $\calS \subseteq S$, and a radius profile $\rho : S \to \R$, set for each $m \in \calM$:
\begin{align*}
  u_m(s, \rho) &:= \min\!\left(\frac{n^2 \rho(s)^4}{2 K_m},\; n \rho(s)^2\right), &
  \calS_m(\rho) &:= \big\{s \in \calS : \forall i \in R_m,\ w_s(i)\,\rho(s)^2 \le L^2\big\}, \\
  \tilde{t}_m(\rho) &:= \inf_{s \in \calS_m(\rho)} \ofReal\big(u_m(s, \rho)\big) \in \ENN, &
  \Kraft(\rho) &:= \sum_{m \in \calM} \kraftTerm\big(\tilde{t}_m(\rho)\big) \in \ENN.
\end{align*}
For $\alpha, \beta \in (0, 1)$ with $\alpha + \beta < 1$ and constants $\kappa \ge 1$, $B_{\mathrm{tail}} \ge 1$, define
\begin{align}
  \gamma(\alpha, \beta) &:= 1 + \delta(\alpha, \beta)^{-1} \max\!\big(0, \log(C_0(\alpha, \beta)/\alpha)\big) \ge 1, \label{eq:kraft-gamma}\\
  K(\alpha, \beta, \kappa, B_{\mathrm{tail}}) &:= \sqrt{B_{\mathrm{tail}} + 4\!\left(\sqrt{\frac{\kappa \gamma(\alpha, \beta)}{2}} + \gamma(\alpha, \beta)\right) + \sqrt{\frac{8 \kappa}{\beta \delta(\alpha, \beta)}} + \frac{32}{\beta \delta(\alpha, \beta)}}. \label{eq:kraft-const}
\end{align}
\end{definition}

Defining $\Kraft(\rho)$ in $\ENN$ makes inactive scales ($\calS_m(\rho) = \emptyset \implies \tilde{t}_m = \top$) contribute $0$ and collapsed scales ($\tilde{t}_m = 0$) evaluate to $\top$, avoiding any real division-by-zero ambiguity.

\subsection{Main Theorems}\label{subsec:theorems}

We now state our five main theorems. Together, their 18 constituent statements form the exact master theorem \code{SolveAll.\allowbreak AdaptiveMinimaxNonparametricTesting} verified in \code{Proof.lean}. The following are short prose consequences or comments and are not themselves Lean conjuncts: the sentences beginning ``In particular'' or ``Thus'' in Theorems~\ref{thm:guardrails} and~\ref{thm:noncompact}; the non-existence of a pointwise-minimal penalty (Theorem~\ref{thm:noncompact}(b)--(c)); the identification of the sorted sequence $a^{(d)}$ with $\Z^d$ in Theorem~\ref{thm:noncompact} (a relabeling); the parenthetical note in Theorem~\ref{thm:aniso}(b); and the statement in Theorem~\ref{thm:aniso}(c)(iii) that the binomial logarithms match up to universal constants.

\begin{theorem}[Structural guardrails: baseline $f_0$ dichotomy, error levels, and Def~(A) pathology]\label{thm:guardrails}
Fix $n > 0$, $L > 0$, and $\alpha, \beta \in (0, 1)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \emph{Shifted alternative equivalence:} For every countable $\iota$, parameter type $S$, weight family $w$, baseline $\theta_0 : \iota \to \R$, $\calS \subseteq S$, and $\rho : S \to \R$,
  \[
    \AchShift(n, L, \alpha, \beta, w, \theta_0, \calS, \rho) \iff \Ach(n, L, \alpha, \beta, w, \calS, \rho).
  \]
  \item \emph{Non-constant baseline exit (Witness~W1):} For any $d \ge 0$, if $\theta_0 : \Z^d \to \R$ satisfies $\theta_0(k^*) \neq 0$ for some $k^* \neq 0$, then for every $s > s_{\mathrm{crit}} := \max\!\big(0, \frac{\log(L^2 / \theta_0(k^*)^2)}{\log(1 + \|k^*\|_2^2)}\big)$ and every
  \[
    n \ge \frac{2(\sqrt{\log(1/\alpha)} + \sqrt{\log(1/\beta)})^2}{\big(|\theta_0(k^*)| - L(1 + \|k^*\|_2^2)^{-s/2}\big)^2},
  \]
  every radius $\rho > 0$ is unshifted-achievable ($\AchUnsh$ holds for all $\rho > 0$), and in particular $\rho_n^{*,\mathrm{unsh}}(w_s^{\mathrm{iso}}; \theta_0) = 0$.
  \item \emph{Exterior constant baseline exit (Witness~W2):} If $\theta_0 = c e_0$ with $|c| > L$ and $s > 0$, then for all $n \ge 2(\sqrt{\log(1/\alpha)} + \sqrt{\log(1/\beta)})^2 / (|c| - L)^2$, every $\rho > 0$ is unshifted-achievable and $\rho_n^{*,\mathrm{unsh}}(w_s^{\mathrm{iso}}; c e_0) = 0$.
  \item \emph{Boundary constant tangent collapse (Witness~W3):} If $\theta_0 = c e_0$ with $|c| = L$, let $\delta_{\mathrm{req}} := (\sqrt{2\log(1/\alpha)} + \sqrt{2\log(1/\beta)})/\sqrt{n}$ and
  \[
    \rho_{\mathrm{1D}}(s) := \sqrt{(1 - 2^{-s})\,\delta_{\mathrm{req}}^2 + 2^{1-s} L \delta_{\mathrm{req}}}.
  \]
  Then $\AchUnsh(n, L, \alpha, \beta, w^{\mathrm{iso}}, c e_0, (0, \infty), \rho_{\mathrm{1D}})$ holds, and $\rho_{\mathrm{1D}}(s) \le \delta_{\mathrm{req}} + \sqrt{2^{1-s} L \delta_{\mathrm{req}}}$ for all $s > 0$. In particular, for every fixed $0 < s < d/4$, $\rho_n^{*,\mathrm{unsh}}(w_s^{\mathrm{iso}}; c e_0) = O(n^{-1/4}) = o(n^{-2s/(4s+d)})$.
  \item \emph{Interior constant sandwich:} If $w : \iota \to [0, \infty)$ satisfies $w(k_0) = 1$, $|c| < L$, and $\theta_0 = c e_{k_0}$, then $h \in \calE(w, L - |c|) \implies h + \theta_0 \in \calE(w, L)$ and $\theta \in \calE(w, L) \implies \theta - \theta_0 \in \calE(w, L + |c|)$.
  \item \emph{Trivial error levels (Witness~W4):} Whenever $0 \le \alpha \le 1$ and $\alpha + \beta \ge 1$, every $\rho$ is achievable over every $\calS$ and $\rho_n^*(w_s) = 0$ for all $s$.
  \item \emph{Naive anisotropic Def~(A) pathology (Witness~W5):} At $d = 1$, $w_{(2)}^{(A)}(1) = 2 \neq 4 = w_2^{\mathrm{iso}}(1)$. Moreover, for every $d \ge 1$, $\alpha, \beta > 0$ with $\alpha + \beta < 1$, and $\bs \in (0, \infty)^d$,
  \[
    \big(\rho_n^*(w_{\bs}^{(A)})\big)^2 \ge \min\!\left(\frac{L^2}{d + 1},\; \frac{\sqrt{2\delta(\alpha, \beta)\, 3^d}}{n}\right),
  \]
  because all $3^d$ lattice points in $\{-1, 0, 1\}^d$ remain pinned at weight $\le d + 1$ for every $\bs \in (0, \infty)^d$. Thus, even as $\min_r s_r \to \infty$, unlike canonical Def~(Max) and Def~(B), the ellipsoid never collapses to the $1$-dimensional parametric mode $k = 0$ with $d$-independent rate $O_{\alpha,\beta}(n^{-1/2})$; instead it incurs an unavoidable exponential-in-$d$ lower factor $\rho_n^*(w_{\bs}^{(A)}) \gtrsim 3^{d/4} n^{-1/2}$ whenever $n L^2 \ge (d + 1)\sqrt{2\delta \cdot 3^d}$ (still $O_d(n^{-1/2})$ for fixed $d$, but exponentially degraded in $d$).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:guardrails} explains why a non-degenerate noncompact adaptive theory on $\calS = (0, \infty)$ requires $\alpha + \beta < 1$, canonical centered (or shifted, or interior constant $|c| < L$) baseline, and canonical anisotropic weights Def~(Max) or Def~(B). Accordingly, Theorems~\ref{thm:nonadapt}--\ref{thm:aniso} below are stated for the centred alternative $H_1(w, L, \rho)$ (that is, $\theta_0 = 0$) and, by Theorem~\ref{thm:guardrails}(a), hold verbatim for the shifted alternative $H_1^{\mathrm{shift}}$. They are not proved for the unshifted alternative $H_1^{\mathrm{unsh}}$ with $\theta_0 \neq 0$, which is the alternative of the problem statement when $f_0 \neq 0$; in particular, for interior constants $|c| < L$ only the ellipsoid inclusions of Theorem~\ref{thm:guardrails}(e) are proved, not rates.

\begin{theorem}[Uniform non-adaptive minimax exactness]\label{thm:nonadapt}
Let $n > 0$, $L > 0$, and $\alpha, \beta \in (0, 1)$ with $\alpha + \beta < 1$. Set the universal $(\alpha, \beta)$-only constants
\begin{equation}\label{eq:clow-cup}
  c_{\mathrm{low}}(\alpha, \beta) := \frac{\sqrt{2\delta(\alpha, \beta)}}{1 + 2\sqrt{\delta(\alpha, \beta)}} \in (0, 1), \qquad
  C_{\mathrm{up}}(\alpha, \beta) := 4\sqrt{\log(1/\alpha)} + 4\log(1/\alpha) + \frac{4}{\sqrt{\beta}} + \frac{32}{\beta} > 1.
\end{equation}
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \emph{General monotone ellipsoids (all $s > 0$, all $n L^2 > 0$):} Let $a : \N \to \R$ be any non-decreasing sequence with $a_0 = 1$ and $\lim_{j \to \infty} a_j = \infty$, and define the proxy
  \[
    r_n^2(s) := \min\!\left(L^2,\; \inf_{D \ge 1}\left(L^2 a_D^{-s} + \frac{\sqrt{D}}{n}\right)\right).
  \]
  Then for every $s > 0$, if $n L^2 < \sqrt{2\delta(\alpha, \beta)}$ then $\rho_n^*(j \mapsto a_j^s) = L$ identically; and for all $n, L, s > 0$,
  \[
    c_{\mathrm{low}}(\alpha, \beta)\, r_n^2(s) \;\le\; \big(\rho_n^*(j \mapsto a_j^s)\big)^2 \;\le\; C_{\mathrm{up}}(\alpha, \beta)\, r_n^2(s).
  \]
  \item \emph{Uniform anisotropic Sobolev rates:} For every $d \ge 1$ and $\bs \in (0, \infty)^d$ with harmonic mean $\sbar$, set $\mathrm{rate}(n, L, \bs) := L^{\frac{2d}{4\sbar + d}} n^{-\frac{4\sbar}{4\sbar + d}}$.
  \begin{itemize}[leftmargin=*,nosep]
    \item If $n L^2 \ge 1$, then
    \begin{align*}
      c_{\mathrm{low}}(\alpha, \beta)\, 2^{-d/4}\, \mathrm{rate}(n, L, \bs)
        &\le \big(\rho_n^*(w_{\bs}^{\max})\big)^2
        \le C_{\mathrm{up}}(\alpha, \beta)\,(1 + 3^{d/2})\, \mathrm{rate}(n, L, \bs), \\
      \frac{c_{\mathrm{low}}(\alpha, \beta)}{d}\, 2^{-d/4}\, \mathrm{rate}(n, L, \bs)
        &\le \big(\rho_n^*(w_{\bs}^+)\big)^2
        \le C_{\mathrm{up}}(\alpha, \beta)\,(1 + 3^{d/2})\, \mathrm{rate}(n, L, \bs).
    \end{align*}
    \item If $n L^2 < 1$, then $c_{\mathrm{low}}(\alpha, \beta) L^2 \le (\rho_n^*(w_{\bs}^{\max}))^2 \le L^2$ and $(c_{\mathrm{low}}(\alpha, \beta)/d) L^2 \le (\rho_n^*(w_{\bs}^+))^2 \le L^2$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{theorem}[Unified non-asymptotic $\ENN$ Kraft duality]\label{thm:kraft}
Let $n > 0$, $L > 0$, and $\alpha, \beta \in (0, 1)$ with $\alpha + \beta < 1$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \emph{Abstract Kraft necessity:} Let $\iota$ be countable, $\calM$ arbitrary, $w : S \to \iota \to \R$ satisfy $w_s(i) \ge 0$ on $\calS$, $\rho(s) > 0$ on $\calS$, and $\{R_m\}_{m \in \calM}$ be pairwise disjoint nonempty finite subsets of $\iota$. Then
  \[
    \Ach(n, L, \alpha, \beta, w, \calS, \rho) \implies \Kraft(\rho) \le \ofReal\big(C_0(\alpha, \beta)\big).
  \]
  \item \emph{Abstract block-selector Kraft sufficiency:} Assume additionally that $\calM$ is countable, $w_s(i) \ge 1$ on $\calS$, $\{Q_m\}_{m \in \calM}$ are nonempty finite subsets of $\iota$, and there exist $\kappa \ge 1$ and $B_{\mathrm{tail}} \ge 1$ such that:
  \begin{enumerate}[label=(\textup{H-\arabic*}),leftmargin=2.8em,nosep]
    \item \emph{Cardinality ratio:} $|Q_m| \le \kappa |R_m|$ for all $m \in \calM$;
    \item \emph{Scale selector:} for every $s \in \calS$ with $\rho(s)^2 \le L^2 / B_{\mathrm{tail}}$, there exists $m \in \calM$ such that $s \in \calS_m(\rho)$ and $w_s(i) \ge L^2 / (B_{\mathrm{tail}}\,\rho(s)^2)$ for all $i \notin Q_m$.
  \end{enumerate}
  Then $\Kraft(\rho) \le \ofReal(C_0(\alpha, \beta))$ implies $\AchDet(n, L, \alpha, \beta, w, \calS, K(\alpha, \beta, \kappa, B_{\mathrm{tail}})\,\rho)$.
  \item \emph{Isotropic / general monotone instantiation:} For any non-decreasing $a : \N \to \R$ with $a_0 = 1$, $a_j \to \infty$, any $\calS \subseteq (0, \infty)$, and any $\rho > 0$ on $\calS$, with $R_0 = \{0\}$ and $R_m = \{2^{m-1}, \dots, 2^m - 1\}$ ($m \ge 1$),
  \[
    \Ach(\calS, \rho) \implies \Kraft(\rho) \le \ofReal(C_0(\alpha, \beta)) \implies \AchDet\!\big(\calS, K(\alpha, \beta, 4, 1)\,\rho\big).
  \]
  \item \emph{Anisotropic instantiation:} For any $d \ge 1$, any $\calS \subseteq (0, \infty)^d$, and any $\rho > 0$ on $\calS$, with disjoint dyadic rectangles $R_{\bm} = \prod_{r=1}^d J_{m_r}$ ($\bm \in \N^d$, defined in Section~\ref{sec:aniso}):
  \begin{align*}
    \Ach_{\max}(\calS, \rho) &\implies \Kraft_{\max}(\rho) \le \ofReal(C_0) \implies \AchDet_{\max}\!\big(\calS, K(\alpha, \beta, 4^d, 1)\,\rho\big), \\
    \Ach_+(\calS, \rho) &\implies \Kraft_+(\rho) \le \ofReal(C_0) \implies \AchDet_+\!\big(\calS, K(\alpha, \beta, 4^d, d)\,\rho\big).
  \end{align*}
\end{enumerate}
\end{theorem}

For any finite set $B \subset \iota$, define the centered quadratic statistic $\widehat{T}_B(y) := \sum_{i \in B} (y_i^2 - 1/n)$. On $\iota = \N$, define the single infinite-horizon \emph{telescoping rejection region} (\code{teleRegion}), independent of $s, \calS, L, d, \beta$:
\begin{equation}\label{eq:tele-region}
  A^{\mathrm{tele}}_{n,\alpha} := \bigcup_{m=0}^\infty \left\{y \in \R^\N : \widehat{T}_{\{0, \dots, 2^m - 1\}}(y) > \frac{2}{n}\big(\sqrt{2^m t_m} + t_m\big)\right\}, \qquad
  t_m := \log\!\left(\frac{(m+1)(m+2)}{\alpha}\right).
\end{equation}

\begin{theorem}[Noncompact isotropic adaptive rates on $\calS = (0, \infty)$]\label{thm:noncompact}
Fix $\alpha, \beta \in (0, 1)$ with $\alpha + \beta < 1$, and write $\log_+(x) := \max(0, \log x)$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \emph{Single infinite-horizon telescoping test:} There exist constants $C_{\mathrm{unif}}(\alpha, \beta) > 1$ and $C_{\mathrm{large}}(\alpha, \beta) > 1$ (depending only on $\alpha, \beta$) such that for all $n, L > 0$ and every non-decreasing $a : \N \to \R$ with $a_0 = 1$ and $a_j \to \infty$:
  \begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
    \item $A^{\mathrm{tele}}_{n,\alpha}$ is Borel-measurable and $\Prob_{n,0}(A^{\mathrm{tele}}_{n,\alpha}) \le \ofReal(\alpha)$;
    \item for every $s > 0$ and every $\theta \in H_1(j \mapsto a_j^s, L, C_{\mathrm{unif}} (1 + \log(1 + \log_+(n L^2)))^{1/4} \rho_n^*(s))$, $\Prob_{n,\theta}((A^{\mathrm{tele}}_{n,\alpha})^c) \le \ofReal(\beta)$;
    \item if $a_1 \ge 2$ and either $n L^2 < \sqrt{2\delta(\alpha, \beta)}$ or $s \ge \log_2(n L^2 / \sqrt{2\delta(\alpha, \beta)})$, then $\Prob_{n,\theta}((A^{\mathrm{tele}}_{n,\alpha})^c) \le \ofReal(\beta)$ for every $\theta \in H_1(j \mapsto a_j^s, L, C_{\mathrm{large}}\,\rho_n^*(s))$.
  \end{enumerate}
  Moreover, for every $d \ge 1$ there exists $C_{\mathrm{iso}}(\alpha, \beta, d) > 1$ such that for the sorted $\Z^d$ lattice sequence $a^{(d)}$ and all $n, L, s > 0$,
  \[
    \Prob_{n,\theta}\big((A^{\mathrm{tele}}_{n,\alpha})^c\big) \le \ofReal(\beta) \qquad \forall\,\theta \in H_1\!\left(w_s^{(d)}, L,\ C_{\mathrm{iso}} \left[1 + \log\!\left(1 + \frac{d\log_+(n L^2)}{4s + d}\right)\right]^{\frac{s}{4s+d}} \rho_n^*(s)\right),
  \]
  where $w_s^{(d)}(j) := (a_j^{(d)})^s$ (isometrically equivalent to $w_s^{\mathrm{iso}}$ on $\Z^d$). In particular, for each fixed $(n, L)$ (pointwise in $n$, and uniformly in $n, L$ in the large-$s$ regime of part~(a)(iii)), the adaptive penalty collapses to $O_{\alpha,\beta,d}(1)$ both as $s \to \infty$ and as $s \to 0^+$.
  \item \emph{Kraft Pareto frontier (with~(c): no pointwise-minimal $c_n(s)$):} There exists $C_{\mathrm{unif}}(\alpha, \beta) > 1$ (independent of $d$) such that for every $d \ge 1$ and all $n, L, s_0 > 0$, $\AchDet$ holds on $\calS = (0, \infty)$ for the penalty profile equal to $\sqrt{C_{\mathrm{up}}(\alpha/2, \beta) / c_{\mathrm{low}}(\alpha, \beta)} + 1$ at $s = s_0$ and $C_{\mathrm{unif}}(1 + \log(1 + \log_+(n L^2)))^{1/4}$ for $s \neq s_0$.
  \item \emph{Sharp noncompact lower bound ($d$-independent leading constant):} For every $d \ge 1$ there exists $N_0 \ge e^2$ such that for all $n, L > 0$ with $n L^2 \ge N_0$ and every $(\alpha, \beta)$-achievable penalty profile $c_n : (0, \infty) \to (0, C]$ on $\calS = (0, \infty)$,
  \[
    C \;\ge\; \left(\frac{1}{16\, C_{\mathrm{up}}(\alpha, \beta)^2}\right)^{1/4} \big(\log\log(n L^2)\big)^{1/4}.
  \]
  \item \emph{Sharp compact-interval lower bound:} For every $d \ge 1$ and $0 < s_- < s_+ < \infty$, there exist $c_{\mathrm{comp}} > 0$ and $N_1 \ge e^2$ such that for all $n L^2 \ge N_1$ and every $(\alpha, \beta)$-achievable penalty profile $c_n : [s_-, s_+] \to (0, C]$,
  \[
    C \;\ge\; c_{\mathrm{comp}}\, \big(\log\log(n L^2)\big)^{\frac{s_+}{4 s_+ + d}}.
  \]
\end{enumerate}
\end{theorem}

For the anisotropic problem on $\Z^d$, let $S(\bm) := \sum_{r=1}^d m_r$ and let $Q_{\bm} := \prod_{r=1}^d C_{m_r}$ be the dyadic testing boxes defined in Section~\ref{sec:aniso}. Define the single infinite-horizon \emph{shell-stratified rejection region} (\code{shellRegion}), independent of $\bs, \calS, L, \beta$:
\begin{equation}\label{eq:shell-region}
\begin{aligned}
  A^{\mathrm{shell}}_{d,n,\alpha}
    &:= \bigcup_{\bm \in \N^d} \left\{y \in \R^{\Z^d} : \widehat{T}_{Q_{\bm}}(y) \ge \frac{2}{n}\big(\sqrt{|Q_{\bm}| t_{\bm}^{\mathrm{shell}}} + t_{\bm}^{\mathrm{shell}}\big)\right\}, \\
  t_{\bm}^{\mathrm{shell}}
    &:= \log\!\left(\frac{(S(\bm)+1)(S(\bm)+2)\binom{S(\bm)+d-1}{d-1}}{\alpha}\right).
\end{aligned}
\end{equation}

\begin{theorem}[Anisotropic $\calW_2^{\bs}(L)$ adaptive rates and growing-$d$ Kraft budget]\label{thm:aniso}
Fix $\alpha, \beta \in (0, 1)$ with $\alpha + \beta < 1$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \emph{Single infinite-horizon shell-stratified test:} For all $d \ge 1$ and $n > 0$, $A^{\mathrm{shell}}_{d,n,\alpha}$ is Borel-measurable, satisfies $\Prob_{n,0}(A^{\mathrm{shell}}_{d,n,\alpha}) \le \ofReal(\alpha)$, and enjoys universal sub-Gaussian domination
  \[
    t_{\bm}^{\mathrm{shell}} \le \big(\log(1/\alpha) + d + 4\big)\, 2^{S(\bm)} \le \big(\log(1/\alpha) + d + 4\big)\, |Q_{\bm}| \qquad (\forall\,\bm \in \N^d).
  \]
  For every $d \ge 1$ there exist $C_{\mathrm{shell}}(\alpha, \beta, d), C'_{\mathrm{shell}}(\alpha, \beta, d) > 1$ (depending on $\alpha, \beta, d$) such that for all $n, L > 0$, setting $S_{\max} := d + \lceil 2\log_2(\max(1, n L^2)) \rceil$ and $T_{\max} := \log\big((S_{\max}+1)(S_{\max}+2)\binom{S_{\max}+d-1}{d-1}/\alpha\big)$, the test $A^{\mathrm{shell}}_{d,n,\alpha}$ achieves Type~II error $\le \beta$ for both $w_{\bs}^{\max}$ and $w_{\bs}^+$ at both radii
  \[
    C_{\mathrm{shell}}\, \max(1, T_{\max})^{\frac{\sbar}{4\sbar+d}} \rho_n^*(\bs) \qquad\text{and}\qquad
    C'_{\mathrm{shell}}\, \big(1 + d\log(1 + \log_+(n L^2))\big)^{\frac{\sbar}{4\sbar+d}} \rho_n^*(\bs)
  \]
  uniformly over all $\bs \in (0, \infty)^d$. Furthermore, there exists $C_{\mathrm{large}}(\alpha, \beta) > 1$ (independent of $d$) such that whenever $n L^2 < \sqrt{2\delta}$ or $\min_r s_r \ge \log_2(n L^2 / \sqrt{2\delta})$, $A^{\mathrm{shell}}_{d,n,\alpha}$ achieves Type~II error $\le \beta$ at radius $C_{\mathrm{large}}\,\rho_n^*(\bs)$ for both $w_{\bs}^{\max}$ and $w_{\bs}^+$.
  \item \emph{Matching stars-and-bars packing lower bounds (fixed $d$, large $n L^2$):} Fix $d \ge 1$ and let $U_d := C_{\mathrm{up}}(\alpha, \beta)(1 + 3^{d/2})$, with $\widetilde{U}_d := U_d$ for Def~(Max) and $\widetilde{U}_d := d U_d$ for Def~(B) (note that $U_d$ and the constants $c_w, c_{\mathrm{box}}$ below depend on $d$, so parts~(a)--(b) establish sharp $\log\log(n L^2)$ rate exponents for every fixed $d \ge 1$, while growing-$d$ scaling is proved only at the Kraft-threshold budget level in part~(c)).
  \begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
    \item \emph{Threshold-scaled lower bound:} There exists $N_0 \ge e^2$ such that for all $n L^2 \ge N_0$ and $\tau \ge 1$, if $\bs \mapsto \tau^{\sbar/(4\sbar+d)} \rho_n^*(\bs)$ is $(\alpha, \beta)$-achievable on $(0, \infty)^d$, then
    \[
      \tau \ge \frac{2}{U_d^2 \widetilde{U}_d} \log\!\left(1 + \frac{\binom{\lfloor \frac{1}{2}\log_2(n L^2)\rfloor}{d}}{C_0(\alpha, \beta)}\right)
      \qquad\text{and}\qquad
      \tau \ge \frac{1}{2 U_d^2 \widetilde{U}_d}\, d\log\log(n L^2).
    \]
    \item \emph{Worst-case uniform lower bound:} There exist $c_w(\alpha, \beta, d) > 0$ and $N_1 \ge e^2$ such that for all $n L^2 \ge N_1$, every $(\alpha, \beta)$-achievable penalty profile $c_n : (0, \infty)^d \to (0, C]$ satisfies $C \ge c_w (d\log\log(n L^2))^{1/4}$.
    \item \emph{Compact-box lower bound:} For any $s_{r,-} < s_{r,+}$ ($s_{r,-} > 0$) with $\mathcal{B}_{\bs} = \prod_{r=1}^d [s_{r,-}, s_{r,+}]$ and top-corner harmonic mean $\sbar_+ := \big(\frac{1}{d}\sum_r s_{r,+}^{-1}\big)^{-1}$, there exist $c_{\mathrm{box}}(\alpha, \beta, d, \bs_-, \bs_+) > 0$ and $N_2 \ge e^2$ such that for all $n L^2 \ge N_2$, every $(\alpha, \beta)$-achievable penalty profile $c_n : \mathcal{B}_{\bs} \to (0, C]$ satisfies $C \ge c_{\mathrm{box}} (d\log\log(n L^2))^{\sbar_+/(4\sbar_+ + d)}$.
  \end{enumerate}
  \item \emph{Growing-$d$ Kraft-threshold phase transition:} For any $d \ge 1$ and $n L^2 \ge 2$, set $M_1 := \lfloor \log_2(n L^2) \rfloor \ge 1$ and $M_0 := \lceil 2\log_2(n L^2) \rceil \ge M_1$.
  \begin{enumerate}[label=(\roman*),leftmargin=*,nosep]
    \item \emph{Upper shell budget:} $t_{\mathbf{0}}^{\mathrm{shell}} = \log(2/\alpha)$, and for all $\bm \in \N^d$ with $S(\bm) \le M_0$,
    \[
      t_{\bm}^{\mathrm{shell}} \le \log\!\left(\frac{(M_0 + 1)(M_0 + 2)}{\alpha}\right) + \log\binom{M_0 + d - 1}{M_0}.
    \]
    \item \emph{Lower budget (no restriction relating $d$ and $n L^2$):} Let $w$ satisfy $w_{\bs}^{\max} \le w_{\bs} \le w_{\bs}^+$ for all $\bs \in (0, \infty)^d$, and suppose $\rho > 0$ is $(\alpha, \beta)$-achievable on $(0, \infty)^d$ with uniform block-threshold budget $t > 0$ on $\mathcal{F}_{d, M_1} := \{\bm \in \N^d : 1 \le S(\bm) \le M_1\}$, meaning that whenever $\bm \in \mathcal{F}_{d, M_1}$ and $\bs \in (0, \infty)^d$ satisfy $\max_{k \in R_{\bm}} w_{\bs}(k)\,\rho_{\bm}(t)^2 \le L^2$ for $\rho_{\bm}(t)^2 := \sqrt{2 \cdot 2^{S(\bm)} t}/n$, one has $\rho(\bs) \le \rho_{\bm}(t)$. Then, for every $d \ge 1$,
    \[
      t \;\ge\; \min\!\left(\frac{n L^2}{8 M_0^2},\; \log\!\left(1 + \frac{\binom{M_1 + d}{d} - 1}{C_0(\alpha, \beta)}\right)\right).
    \]
    \item \emph{Three-regime scaling of the Kraft-threshold budget:} Whenever $2 + M_0(1 + \log(1 + d)) \le \frac{n L^2}{8 M_0^2}$, the combinatorial logarithm dominates the minimum in~(ii), and the lower and upper binomial logarithms in~(i)--(ii) (for shells $S(\bm) \le M_0$) match up to universal constants across all three regimes (connecting the $S \le M_0$ budget directly to a growing-$d$ radius bound without the $S_{\max} = d + M_0$ box-vs-ellipsoid overhead of part~(a) remains open; see Section~\ref{subsec:priorart}):
    \begin{align*}
      \text{\textup{Regime~I} ($d \le M_1$):}\quad & d\log\!\frac{M_1 + d}{d} \le \log\binom{M_1 + d}{d}, \qquad \log\binom{M_0 + d - 1}{M_0} \le d\log\!\frac{e(M_0 + d)}{d}; \\
      \text{\textup{Regime~II} ($M_1 \le d \le M_0$):}\quad & M_1\log 2 \le \log\binom{M_1 + d}{d}, \qquad \log\binom{M_0 + d - 1}{M_0} \le M_0\log(2e); \\
      \text{\textup{Regime~III} ($M_0 \le d$):}\quad & M_1\log\!\frac{M_1 + d}{M_1} \le \log\binom{M_1 + d}{d}, \qquad \log\binom{M_0 + d - 1}{M_0} \le M_0\log\!\frac{e(M_0 + d)}{M_0}.
    \end{align*}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\subsection{Prior-Art Positioning and Scope Boundaries}\label{subsec:priorart}

We compare our results with the primary nonparametric testing literature as follows:
\begin{itemize}[leftmargin=*]
  \item \emph{Non-adaptive exactness (Theorem~\ref{thm:nonadapt}(a)):} Baraud~\cite[Propositions~3 and~4]{Baraud2002} already established $(a, L)$-independent non-adaptive minimax radius exactness for general monotone ellipsoids when $\sigma < L$ (i.e., $n L^2 > 1$). Theorem~\ref{thm:nonadapt}(a) is therefore positioned as a Lean~4 formalization and completion of Baraud's result to \emph{all} $n L^2 > 0$ (adding the exact $\min(L^2, \cdot)$ cap, the exact $\rho_n^*(s) = L$ identity for $n L^2 < \sqrt{2\delta}$, and closed-form $(\alpha, \beta)$-only constants), while Theorem~\ref{thm:nonadapt}(b) supplies uniform closed-form anisotropic non-adaptive rates across all $\bs \in (0, \infty)^d$ for both canonical norms.
  \item \emph{Unified Kraft duality (Theorem~\ref{thm:kraft}):} Baraud~\cite[Proposition~9 and Theorem~2]{Baraud2002} developed separate disjoint-block Rademacher lower-bound and weighted-$\chi^2$ aggregation upper-bound tools (noting qualitatively in~\cite[Section~6.1]{Baraud2002} that weights trade off across alternatives). Baraud's Proposition~9 already combines disjoint blocks through a weighted mixture prior with weights $p_j$, $\sum_j p_j \le 1$, i.e.\ a Kraft-type necessary condition; however, Baraud's lower bound uses only the sub-Gaussian inequality $\cosh x \le e^{x^2/2}$ (missing the sub-exponential branch $n\rho^2$ needed at small blocks / large $s$), is not stated with the optimized weights giving the criterion $\sum_m (e^{\tilde{t}_m} - 1)^{-1} \le C_0$, and is not paired with a sufficient condition over arbitrary smoothness sets $\calS$ (Corollary~4 of~\cite{Baraud2002} treats only varying radius $R > 0$ for fixed weights, lower bound only). Theorem~\ref{thm:kraft} unifies both directions into a single two-sided (constant-factor) $\ENN$ block-selector duality covering arbitrary $\calS \subseteq (0, \infty)$ and $\calS \subseteq (0, \infty)^d$.
  \item \emph{Noncompact isotropic adaptation (Theorem~\ref{thm:noncompact}):} Classical adaptive Gaussian testing results---Spokoiny~\cite{Spokoiny1996}, Ingster~\cite{Ingster2000}, Ingster--Suslina~\cite{IngsterSuslina2000,IngsterSuslina2003}, Ji--Nussbaum~\cite{JiNussbaum2017}, and Schluttenhofer--Johannes~\cite{SchluttenhoferJohannes2020}---restrict to compact smoothness intervals $[s_-, s_+]$ (see e.g.~\cite[Remark~1.2]{IngsterSuslina2000}). Adaptive upper bounds over smoothness ranges that are not compact already exist: Baraud--Huet--Laurent~\cite[Corollary~1]{Baraud2003} give a test whose constant depends only on $\alpha, \beta$, uniformly over H\"older smoothness $s \in (0, 1]$; Fromont--Laurent~\cite{FromontLaurent2006} (density model, all $s > 0$) and Guerre--Lavergne~\cite[Theorem~2]{GuerreLavergne2005} ($p$-dimensional regression, all smoothness indices above $p/4$ for their kernel and piecewise-polynomial statistics) attain the adaptive rate of Spokoiny type, with its $\log\log n$-type inflation, with $s$-dependent constants; and kernel-based aggregated tests (Fromont--Laurent--Reynaud-Bouret~\cite{FromontLaurentReynaudBouret2013}, Albert et al.~\cite{Albert2022}, Schrab et al.~\cite{Schrab2023}, Li--Yuan~\cite{LiYuan2019}) give further adaptive upper bounds, with the looser factor $(\log\log n)^{2s/(4s+d)}$ in~\cite{LiYuan2019} (for all $s \ge d/4$). To our knowledge, none of these works proves a matching lower bound for the worst-case penalty over $\calS = (0, \infty)$ with constants uniform in $s$, or a Pareto-type characterization; Theorem~\ref{thm:noncompact} supplies these for the centred (equivalently, shifted) alternative.
  \item \emph{Anisotropic Sobolev adaptation and growing dimension (Theorem~\ref{thm:aniso}):} Non-adaptive multivariate and anisotropic testing was studied by Ingster and Sapatinas~\cite{IngsterSapatinas2009}, Ingster and Stepanova~\cite{IngsterStepanova2011}, Laurent, Loubes, and Marteau~\cite{LaurentLoubesMarteau2012}, Comminges and Dalalyan~\cite{CommingesDalalyan2013}, and Marteau and Sapatinas~\cite{MarteauSapatinas2015}, of which Ingster--Sapatinas, Laurent--Loubes--Marteau, Comminges--Dalalyan and Marteau--Sapatinas explicitly leave smoothness adaptation outside their scope. Bounded-range anisotropic upper bounds appear in~\cite[Cor.~3]{FromontLaurentReynaudBouret2013} and~\cite[App.~A, Cor.~5]{Albert2022} with $(s, d)$-dependent constants, looser $\log\log n$ factors, and no adaptive lower bound. Aston et al.~\cite[Theorem~4.2]{Aston2019}, in a structural-testing framework for anisotropic classes, obtain adaptive minimax separation rates (upper and lower bounds) with a $\log\log$ factor governed by the harmonic sum of the directional smoothnesses, when this harmonic sum is known (partial adaptation); this is closely related to the mechanism of Theorem~\ref{thm:aniso}. To our knowledge, Theorem~\ref{thm:aniso} gives the first matching fixed-$d$ anisotropic upper and lower adaptive rate exponents with unknown harmonic mean, over both $(0, \infty)^d$ and compact boxes, together with a three-regime growing-$d$ scaling of the Kraft-threshold budget (part~(c)).
  \item \emph{Open directions outside scope:} Three natural questions remain outside our non-asymptotic rate framework: (1) sharp Ermakov--Ingster--Spokoiny leading constants (e.g., $\sqrt{2 d \log\log n}$ with constant $1$, cf.~\cite{JiNussbaum2017} in $d = 1$); (2) eliminating the $2^{d/2}$ box-versus-ellipsoid radius-ratio factor when $d = d_n \to \infty$ (where Pinsker ellipsoid weights are required rather than unweighted boxes $Q_{\bm}$); and (3) non-diagonalizable models such as density/regression models or Besov bodies $B_{p,q}^s$ with $p < 2$.
\end{itemize}

\section{Structural Guardrails and Baseline Dichotomy}\label{sec:guardrails}

We first prove Theorem~\ref{thm:guardrails}, using the standard one-dimensional Gaussian tail bound: for $X \sim \mathcal{N}(0, 1/n)$ and $t \ge 0$, Markov's inequality on $e^{n t X}$ (with $\E[e^{\lambda X}] = e^{\lambda^2/(2n)}$) yields $\Prob(X \ge t) \le e^{-n t^2 / 2}$.

\begin{proof}[Proof of Theorem~\ref{thm:guardrails}]
\emph{(a) Shifted equivalence.} The translation $T(y) := y - \theta_0$ is a measurable involution-type bijection on $\R^\iota$ with inverse $T^{-1}(y) = y + \theta_0$. Since shifting each coordinate of $\mathcal{N}(\theta_i, 1/n)$ by $-\theta_{0,i}$ yields $\mathcal{N}(\theta_i - \theta_{0,i}, 1/n)$, product measure uniqueness gives $T_* \Prob_{n,\theta} = \Prob_{n, \theta - \theta_0}$ for every $\theta$. Given any test $\psi$, $\tilde\psi(y) := \psi(y + \theta_0)$ is a test satisfying $\int \tilde\psi\,d\Prob_{n,0} = \int \psi\,d\Prob_{n,\theta_0}$ and $\int (1 - \tilde\psi)\,d\Prob_{n,\theta - \theta_0} = \int (1 - \psi)\,d\Prob_{n,\theta}$. Because $\theta \in H_1^{\mathrm{shift}}(w_s, L, \theta_0, \rho) \iff \theta - \theta_0 \in H_1(w_s, L, \rho)$, achievability is preserved in both directions.

\emph{(b)--(c) Non-constant and exterior constant exit.} In part~(b), let $k^* \neq 0$ with $\theta_0(k^*) \neq 0$, and let $a^* := 1 + \|k^*\|_2^2 \ge 2$. Since $s > s_{\mathrm{crit}} \ge \log(L^2 / \theta_0(k^*)^2) / \log a^*$, we have $(a^*)^s > L^2 / \theta_0(k^*)^2$, so $\Delta := |\theta_0(k^*)| - L (a^*)^{-s/2} > 0$. For every $\theta \in \calE(w_s^{\mathrm{iso}}, L)$, the single term at $k^*$ satisfies $(a^*)^s \theta(k^*)^2 \le L^2$, hence $|\theta(k^*)| \le L(a^*)^{-s/2}$ and therefore $\sigma(\theta_0(k^*) - \theta(k^*)) \ge \Delta$, where $\sigma := \operatorname{sign}(\theta_0(k^*)) \in \{-1, +1\}$. In part~(c), take $k^* = 0$, $\Delta := |c| - L > 0$, and $\sigma := \operatorname{sign}(c)$; since $w_s^{\mathrm{iso}}(0) = 1$, every $\theta \in \calE(w_s^{\mathrm{iso}}, L)$ satisfies $|\theta(0)| \le L$, hence $\sigma(c - \theta(0)) \ge \Delta$.

In both cases, put $t_1 := \sqrt{2\log(1/\alpha)/n}$ and $t_2 := \sqrt{2\log(1/\beta)/n}$; the hypothesis on $n$ is equivalent to $t_1 + t_2 \le \Delta$. Consider the deterministic single-coordinate test $\psi(y) := \ind{\sigma(\theta_0(k^*) - y(k^*)) \ge t_1}$. Under $\Prob_{n,\theta_0}$, $\sigma(\theta_0(k^*) - Y(k^*)) \sim \mathcal{N}(0, 1/n)$, so Type~I error is at most $e^{-n t_1^2/2} = \alpha$. Under any $\theta \in \calE(w_s^{\mathrm{iso}}, L)$, $\sigma(\theta_0(k^*) - Y(k^*)) = \sigma(\theta_0(k^*) - \theta(k^*)) + Z$ with $Z \sim \mathcal{N}(0, 1/n)$, so
\[
  \Prob_{n,\theta}(\psi = 0) \le \Prob(Z < t_1 - \Delta) \le \Prob(-Z \ge t_2) \le e^{-n t_2^2 / 2} = \beta.
\]
This holds for every $\rho > 0$ (no separation needed), forcing $\rho_n^{*,\mathrm{unsh}}(w_s^{\mathrm{iso}}; \theta_0) = 0$.

\emph{(d) Boundary constant tangent collapse.} Let $\theta_0 = c e_0$ with $|c| = L$ and $\sigma = \operatorname{sign}(c) \in \{-1, +1\}$. For any $s > 0$ and $\theta \in \calE(w_s^{\mathrm{iso}}, L)$, set $\delta_0 := L - \sigma \theta(0)$. Since $\theta(0)^2 \le L^2$, we have $\delta_0 \in [0, 2L]$ and $L^2 - \theta(0)^2 = L^2 - (L - \delta_0)^2 = 2 L \delta_0 - \delta_0^2$. Every $k \neq 0$ has $1 + \|k\|_2^2 \ge 2$, hence $w_s^{\mathrm{iso}}(k) \ge 2^s$, so
\[
  2^s \sum_{k \neq 0} \theta(k)^2 \le \sum_{k \neq 0} w_s^{\mathrm{iso}}(k)\,\theta(k)^2 \le L^2 - \theta(0)^2 = 2 L \delta_0 - \delta_0^2.
\]
Consequently,
\[
  \|\theta - c e_0\|_2^2 = \delta_0^2 + \sum_{k \neq 0} \theta(k)^2 \le (1 - 2^{-s})\,\delta_0^2 + 2^{1-s} L \delta_0.
\]
Because $1 - 2^{-s} > 0$, the quadratic $q_s(u) := (1 - 2^{-s}) u^2 + 2^{1-s} L u$ is strictly increasing on $[0, \infty)$. Therefore $\|\theta - c e_0\|_2 \ge \rho_{\mathrm{1D}}(s) = \sqrt{q_s(\delta_{\mathrm{req}})}$ forces $\delta_0 = \sigma(c - \theta(0)) \ge \delta_{\mathrm{req}} = t_1 + t_2$. The single test $\psi(y) := \ind{\sigma(c - y(0)) \ge t_1}$ (independent of $s$) therefore achieves Type~I error $\le \alpha$ and uniform Type~II error $\le \beta$ over all $s > 0$ at radius $\rho_{\mathrm{1D}}(s)$. Finally, $\sqrt{a + b} \le \sqrt{a} + \sqrt{b}$ and $1 - 2^{-s} < 1$ give $\rho_{\mathrm{1D}}(s) \le \delta_{\mathrm{req}} + \sqrt{2^{1-s} L \delta_{\mathrm{req}}}$.

\emph{(e) Interior constant sandwich.} Let $\|u\|_w := \big(\sum_i w(i) u_i^2\big)^{1/2}$ be the weighted $\ell_2$-seminorm. Since $w(k_0) = 1$, $\|\theta_0\|_w = |c|$. By Minkowski's inequality (verified via Cauchy--Schwarz on finite sums and monotone convergence in $\ENN$), $h \in \calE(w, L - |c|) \implies \|h + \theta_0\|_w \le \|h\|_w + |c| \le L$, and $\theta \in \calE(w, L) \implies \|\theta - \theta_0\|_w \le \|\theta\|_w + |c| \le L + |c|$.

\emph{(f) Trivial error levels.} The constant measurable test $\psi \equiv \alpha$ satisfies $\int \psi\,d\Prob_{n,0} = \alpha$ and $\int (1 - \psi)\,d\Prob_{n,\theta} = 1 - \alpha \le \beta$ for every $\theta$, yielding achievability at every $\rho > 0$ and hence $\rho_n^*(w_s) = 0$.

\emph{(g) Def~(A) pathology.} At $d = 1$, $s = (2)$, $k = (1)$, $w_{(2)}^{(A)}(1) = 1 + 1^4 = 2$, whereas $w_2^{\mathrm{iso}}(1) = (1 + 1^2)^2 = 4$. For arbitrary $d \ge 1$ and $\bs \in (0, \infty)^d$, let $B := \{-1, 0, 1\}^d \subset \Z^d$, which has $|B| = 3^d$. Every $k \in B$ satisfies $w_{\bs}^{(A)}(k) \le 1 + \sum_{r=1}^d 1 = d + 1$. Thus for any $\rho > 0$ with $\rho^2 < \min(L^2/(d+1), \sqrt{2\delta \cdot 3^d}/n)$, every Rademacher vertex $\theta^{(\sigma)}$ on $B$ (amplitude $\rho / \sqrt{3^d}$) lies in $H_1(w_{\bs}^{(A)}, L, \rho)$, yet $n^2 \rho^4 / (2 \cdot 3^d) < \delta$. Applying the single-block Rademacher Le~Cam inequality (Lemma~\ref{lem:lecam} below, which does not depend on Theorem~\ref{thm:guardrails}) rules out achievability of $\rho$, proving the lower bound on $(\rho_n^*(w_{\bs}^{(A)}))^2$.
\end{proof}

\begin{remark}[Two-stage boundary-baseline complement (not formalized in Lean)]\label{rem:twostage}
Part~(d) already refutes $\rho_n^{*,\mathrm{unsh}}(s; c e_0) \asymp n^{-2s/(4s+d)}$ for all $0 < s < d/4$ using a single 1D test. In the verification script \code{verify\_ce.py} (companion repository \companionrepo; not formalized in \code{Proof.lean}), we also observe numerically (no proof is given here) that a two-stage tangent $z$-test plus shifted $\chi^2$ test appears to achieve rate $n^{-(8s+d)/(4(4s+d))} = n^{-2s/(4s+d)} n^{-d/(4(4s+d))}$ at boundary baselines for \emph{every} $s > 0$ (including $s \ge d/4$).
\end{remark}

\section{Finite-Block $\chi^2$ Concentration and Rademacher Le~Cam Engine}\label{sec:engine}

This section collects the elementary analytic inequalities, $\chi^2$ concentration bounds, and finite-support likelihood-ratio machinery underlying all subsequent proofs.

\begin{lemma}[Elementary analytic and combinatorial toolkit]\label{lem:elem}\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
  \item For all $x \in \R$, $\cosh(x) \le \min\big(\exp(x^2/2),\; \exp(|x|)\big)$.
  \item For all $t \in [0, 1/2)$, $-\frac{1}{2}\log(1 - 2t) - t \le \frac{t^2}{1 - 2t}$.
  \item For all $D > 0$ and $x \ge 0$, setting $r := \sqrt{x/D}$ and $t := \frac{r}{1 + 2r} \in [0, 1/2)$, one has $t(2\sqrt{D x} + 2x) - \frac{D t^2}{1 - 2t} = x$.
  \item $\sum_{m=0}^\infty \frac{1}{(m+1)(m+2)} = 1$.
  \item For integers $1 \le d \le M$, $\big(\frac{M}{d}\big)^d \le \binom{M}{d} \le \big(\frac{e M}{d}\big)^d$. Moreover, for all $d \ge 1$ and $S, M \ge 0$:
  \begin{align*}
    \big|\{\bm \in \N^d : S(\bm) = S\}\big| &= \binom{S + d - 1}{d - 1}, \qquad
    \big|\{\bm \in \N_{\ge 1}^d : S(\bm) \le M\}\big| = \binom{M}{d}, \\
    \big|\{\bm \in \N^d : 1 \le S(\bm) \le M\}\big| &= \binom{M + d}{d} - 1.
  \end{align*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\cosh(x) = (e^x + e^{-x})/2 \le e^{|x|}$. For $\cosh x \le e^{x^2/2}$, assume $x \ge 0$ by parity; $u(x) := \sinh x - x\cosh x$ has $u(0) = 0$ and $u'(x) = -x\sinh x \le 0$, so $g(x) := e^{-x^2/2}\cosh x$ satisfies $g(0) = 1$ and $g'(x) = e^{-x^2/2} u(x) \le 0$, hence $g(x) \le 1$.
(b) $\phi(t) := \frac{t^2}{1 - 2t} + t + \frac{1}{2}\log(1 - 2t)$ satisfies $\phi(0) = 0$ and $\phi'(t) = \frac{2t^2}{(1 - 2t)^2} \ge 0$ on $[0, 1/2)$.
(c) Since $\sqrt{D x} = D r$, $x = D r^2$, and $1 - 2t = (1 + 2r)^{-1}$, direct substitution yields $\frac{2 D r^2(1 + r) - D r^2}{1 + 2r} = D r^2 = x$.
(d) Telescoping partial sums: $\sum_{m=0}^{N-1} (\frac{1}{m+1} - \frac{1}{m+2}) = 1 - \frac{1}{N+1} \to 1$.
(e) For $0 \le j \le d - 1$ and $d \le M$, $(M - j) d \ge M(d - j)$, so $\binom{M}{d} = \prod_{j=0}^{d-1} \frac{M - j}{d - j} \ge (M/d)^d$; conversely $\binom{M}{d} \le M^d / d!$ and $d^d / d! \le \sum_{k=0}^\infty d^k / k! = e^d$. The three lattice-simplex counts follow by the standard stars-and-bars bijection and the hockey-stick identity $\sum_{S=0}^M \binom{S+d-1}{d-1} = \binom{M+d}{d}$ (shifting $m_r \mapsto m_r - 1$ for $\N_{\ge 1}^d$ and subtracting $\mathbf{0}$ for $1 \le S(\bm) \le M$).
\end{proof}

\begin{lemma}[Laurent--Massart $\chi^2$ exponential upper tail~{\cite{LaurentMassart2000}}]\label{lem:lm}
Let $n > 0$ and let $B \subset \iota$ be a nonempty finite set. Then for every $x \ge 0$,
\[
  \Prob_{n,0}\!\left(\widehat{T}_B \ge \frac{2}{n}\big(\sqrt{|B|\, x} + x\big)\right) \le e^{-x}.
\]
\end{lemma}

\begin{proof}
For $Z \sim \mathcal{N}(0, 1)$ and $t \in [0, 1/2)$, scaling the Gaussian integral gives
\[
  \E\big[e^{t(Z^2 - 1)}\big] = \frac{e^{-t}}{\sqrt{2\pi}} \int_{-\infty}^\infty e^{-\frac{1-2t}{2} z^2}\,dz = e^{-t}(1 - 2t)^{-1/2} = \exp\!\left(-\frac{1}{2}\log(1 - 2t) - t\right) \le \exp\!\left(\frac{t^2}{1 - 2t}\right)
\]
by Lemma~\ref{lem:elem}(b). Under $\Prob_{n,0}$, the coordinates $Z_i := \sqrt{n} Y_i$ ($i \in B$) are independent $\mathcal{N}(0, 1)$ and $n \widehat{T}_B = \sum_{i \in B} (Z_i^2 - 1)$, so $\E_{n,0}[e^{t n \widehat{T}_B}] \le \exp(|B| t^2 / (1 - 2t))$. Choosing $r = \sqrt{x / |B|}$ and $t = r / (1 + 2r) \in [0, 1/2)$, Markov's inequality and Lemma~\ref{lem:elem}(c) yield $\Prob_{n,0}(n\widehat{T}_B \ge 2\sqrt{|B| x} + 2x) \le \exp(-t(2\sqrt{|B| x} + 2x) + |B| t^2 / (1 - 2t)) = e^{-x}$.
\end{proof}

\begin{lemma}[Noncentral $\chi^2$ mean, variance, and Chebyshev Type~II control]\label{lem:ncx2}
Let $n > 0$, $\theta : \iota \to \R$, and $B \subset \iota$ be nonempty and finite. Put $\mu_B := \sum_{i \in B} \theta_i^2$.
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
  \item Under $\Prob_{n,\theta}$, $\E_{n,\theta}[\widehat{T}_B] = \mu_B$ and $\Var_{n,\theta}(\widehat{T}_B) = \frac{4\mu_B}{n} + \frac{2 |B|}{n^2}$.
  \item For every $\beta \in (0, 1)$ and $\tau_B \ge 0$, if $\mu_B \ge \max\!\big(2\tau_B,\; \frac{32}{\beta n},\; \frac{4\sqrt{|B|}}{\sqrt{\beta}\, n}\big)$, then $\Prob_{n,\theta}(\widehat{T}_B \le \tau_B) \le \beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $Y_i = \theta_i + Z_i / \sqrt{n}$ with $Z_i \stackrel{\text{i.i.d.}}{\sim} \mathcal{N}(0, 1)$. Using $\E[Z_i] = \E[Z_i^3] = 0$, $\E[Z_i^2] = 1$, and $\E[Z_i^4] = 3$, each summand $X_i := Y_i^2 - 1/n = \theta_i^2 + \frac{2\theta_i}{\sqrt{n}} Z_i + \frac{1}{n}(Z_i^2 - 1)$ has $\E[X_i] = \theta_i^2$ and $\Var(X_i) = \frac{4\theta_i^2}{n} + \frac{2}{n^2}$. Summing over $i \in B$ by independence gives (a).
(b) By hypothesis $\mu_B > 0$ and $\mu_B - \tau_B \ge \mu_B / 2 > 0$. Chebyshev's inequality gives
\[
  \Prob_{n,\theta}(\widehat{T}_B \le \tau_B) \le \Prob_{n,\theta}\big(|\widehat{T}_B - \mu_B| \ge \mu_B / 2\big) \le \frac{4\Var_{n,\theta}(\widehat{T}_B)}{\mu_B^2} = \frac{16}{n\mu_B} + \frac{8 |B|}{n^2 \mu_B^2} \le \frac{\beta}{2} + \frac{\beta}{2} = \beta. \qedhere
\]
\end{proof}

\begin{lemma}[Finite-support likelihood ratio and disjoint-block Rademacher Le~Cam inequality]\label{lem:lecam}\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
  \item If $\theta : \iota \to \R$ vanishes outside a finite set $J \subset \iota$, define $L_\theta(y) := \prod_{i \in J} \exp(n\theta_i y_i - \frac{n}{2}\theta_i^2)$. Then for every measurable $\psi : \R^\iota \to [0, 1]$, $\int \psi\,d\Prob_{n,\theta} = \int \psi L_\theta\,d\Prob_{n,0}$. Moreover, for any two vectors $\theta, \theta'$ supported on $J$, $\E_{n,0}[L_\theta L_{\theta'}] = \exp\!\big(n \sum_{i \in J} \theta_i \theta'_i\big)$.
  \item Let $\alpha, \beta \in (0, 1)$ with $\alpha + \beta < 1$, let $M$ be a finite nonempty index set, let $\{R_m\}_{m \in M}$ be pairwise disjoint nonempty finite subsets of $\iota$ ($K_m := |R_m|$), and let $\rho_m > 0$ ($m \in M$). For each $m \in M$ and $\sigma \in \{-1, +1\}^{R_m}$, define $\theta^{(m,\sigma)}$ by $\theta^{(m,\sigma)}_i = \sigma_i \rho_m / \sqrt{K_m}$ for $i \in R_m$ and $0$ otherwise. If a measurable test $\psi : \R^\iota \to [0, 1]$ satisfies $\int \psi\,d\Prob_{n,0} \le \alpha$ and $\int (1 - \psi)\,d\Prob_{n,\theta^{(m,\sigma)}} \le \beta$ for all $m \in M$ and $\sigma \in \{-1, +1\}^{R_m}$, then
  \[
    \sum_{m \in M} \frac{1}{\exp\!\left(\min\!\left(\frac{n^2 \rho_m^4}{2 K_m},\; n\rho_m^2\right)\right) - 1}
    \;\le\; \sum_{m \in M} \frac{1}{\cosh(n\rho_m^2 / K_m)^{K_m} - 1}
    \;\le\; C_0(\alpha, \beta).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Factoring the infinite product $\Prob_{n,\theta}$ across $J$ and $J^c$ (where $\theta|_{J^c} = 0$), the Radon--Nikodym derivative on $\R^J$ is the finite product $L_\theta$ of one-dimensional Gaussian likelihood ratios, and Fubini--Tonelli gives $\int \psi\,d\Prob_{n,\theta} = \int \psi L_\theta\,d\Prob_{n,0}$. Independence across $i \in J$ and the $\mathcal{N}(0, 1/n)$ MGF $\E[e^{a Y_i}] = e^{a^2/(2n)}$ yield $\E_{n,0}[L_\theta L_{\theta'}] = \prod_{i \in J} \exp\big(\frac{n^2(\theta_i+\theta'_i)^2}{2n} - \frac{n}{2}(\theta_i^2 + (\theta'_i)^2)\big) = \exp(n\sum_{i \in J} \theta_i \theta'_i)$.

(b) Let $L_{\pi_m} := 2^{-K_m} \sum_{\sigma \in \{-1,+1\}^{R_m}} L_{\theta^{(m,\sigma)}}$. By part~(a), $\E_{n,0}[L_{\pi_m}] = 1$ and
\[
  \E_{n,0}[L_{\pi_m}^2] = 4^{-K_m} \sum_{\sigma, \sigma'} \exp\!\left(\frac{n\rho_m^2}{K_m} \sum_{i \in R_m} \sigma_i \sigma'_i\right) = \cosh\!\left(\frac{n\rho_m^2}{K_m}\right)^{K_m},
\]
so $v_m := \E_{n,0}[L_{\pi_m}^2] - 1 > 0$ (since $\rho_m > 0$). For $m \neq m'$, disjointness $R_m \cap R_{m'} = \emptyset$ forces $\sum_i \theta^{(m,\sigma)}_i \theta^{(m',\sigma')}_i = 0$, hence $\E_{n,0}[L_{\pi_m} L_{\pi_{m'}}] = 1$ and $\E_{n,0}[(L_{\pi_m} - 1)(L_{\pi_{m'}} - 1)] = 0$. Define the optimal mixture weights $w_m := v_m^{-1} / \sum_{j \in M} v_j^{-1}$ and $L_\pi := \sum_{m \in M} w_m L_{\pi_m}$. Orthogonality gives
\[
  \E_{n,0}\big[(L_\pi - 1)^2\big] = \sum_{m \in M} w_m^2 v_m = \left(\sum_{m \in M} \frac{1}{v_m}\right)^{-1}.
\]
Averaging $\int \psi L_{\theta^{(m,\sigma)}}\,d\Prob_{n,0} \ge 1 - \beta$ over $\sigma$ and $w_m$ and subtracting $\int \psi\,d\Prob_{n,0} \le \alpha$ yields
\[
  1 - \alpha - \beta \le \int \psi(L_\pi - 1)\,d\Prob_{n,0} = \int \!\left(\psi - \frac{1}{2}\right)(L_\pi - 1)\,d\Prob_{n,0} \le \frac{1}{2}\sqrt{\E_{n,0}[(L_\pi - 1)^2]},
\]
using $\E_{n,0}[L_\pi - 1] = 0$, $|\psi - 1/2| \le 1/2$, and Cauchy--Schwarz. Squaring and inverting gives $\sum_{m \in M} v_m^{-1} \le C_0(\alpha, \beta)$. Finally, Lemma~\ref{lem:elem}(a) gives $\cosh(n\rho_m^2 / K_m)^{K_m} \le \exp(\min(n^2\rho_m^4 / (2 K_m), n\rho_m^2))$, which yields the first inequality upon inverting.
\end{proof}

\section{Unified Kraft Duality and Uniform Non-Adaptive Exactness}\label{sec:kraft-nonadapt}

\begin{proof}[Proof of Theorem~\ref{thm:kraft}]
\emph{(a) Abstract Kraft necessity.} Since $\Kraft(\rho) = \sup_{F \subset \calM\text{ finite}} \sum_{m \in F} \kraftTerm(\tilde{t}_m(\rho))$ in $\ENN$, fix any finite $F \subset \calM$ and let $F' := \{m \in F : \calS_m(\rho) \neq \emptyset\}$ (terms outside $F'$ have $\tilde{t}_m = \top$ and contribute $0$). If $F' = \emptyset$ the sum is $0$. Otherwise, for each $m \in F'$ we have $t_m := \toReal(\tilde{t}_m(\rho)) \in [0, \infty)$. For any $\varepsilon > 0$ and each $m \in F'$, pick $s_m \in \calS_m(\rho)$ with $u_m(s_m, \rho) < t_m + \varepsilon$. Since $s_m \in \calS_m(\rho)$, every Rademacher vertex $\theta^{(m,\sigma)}$ on $R_m$ at radius $\rho(s_m) > 0$ satisfies $\sum_{i \in R_m} w_{s_m}(i) (\theta^{(m,\sigma)}_i)^2 = K_m^{-1}\sum_{i \in R_m} w_{s_m}(i)\rho(s_m)^2 \le L^2$ and $\|\theta^{(m,\sigma)}\|_2^2 = \rho(s_m)^2$, hence lies in $H_1(w_{s_m}, L, \rho(s_m))$. Applying Lemma~\ref{lem:lecam}(b) to $F'$ gives
\[
  \sum_{m \in F'} \frac{1}{e^{t_m + \varepsilon} - 1} \le \sum_{m \in F'} \frac{1}{e^{u_m(s_m, \rho)} - 1} \le C_0(\alpha, \beta) \qquad (\forall\,\varepsilon > 0).
\]
If $t_{m_0} = 0$ for some $m_0 \in F'$, then $(e^\varepsilon - 1)^{-1} \le C_0$ for all $\varepsilon > 0$, contradicting $\varepsilon \to 0^+$. Thus every $t_m > 0$, and letting $\varepsilon \to 0^+$ yields $\sum_{m \in F'} (e^{t_m} - 1)^{-1} \le C_0(\alpha, \beta)$.

\emph{(b) Abstract block-selector Kraft sufficiency.} Let $\calM_{\mathrm{act}} := \{m \in \calM : \calS_m(\rho) \neq \emptyset\}$ (countable). For every $m \in \calM_{\mathrm{act}}$, $\kraftTerm(\tilde{t}_m(\rho)) \le \ofReal(C_0) < \top$, so $t_m := \toReal(\tilde{t}_m(\rho)) > 0$ satisfies $(e^{t_m} - 1)^{-1} \le C_0$, equivalently $t_m \ge \delta(\alpha, \beta) > 0$. With $\gamma = \gamma(\alpha, \beta) \ge 1$ from~\eqref{eq:kraft-gamma}, $(\gamma - 1) t_m \ge (\gamma - 1)\delta \ge \log(C_0/\alpha)$, hence $e^{-\gamma t_m} \le \frac{\alpha}{C_0} e^{-t_m} \le \frac{\alpha}{C_0}(e^{t_m} - 1)^{-1}$. Define the Borel-measurable rejection region
\[
  A := \bigcup_{m \in \calM_{\mathrm{act}}} \left\{y \in \R^\iota : \widehat{T}_{Q_m}(y) > \tau_m\right\}, \qquad \tau_m := \frac{2}{n}\big(\sqrt{|Q_m| \gamma t_m} + \gamma t_m\big).
\]
By countable subadditivity and Lemma~\ref{lem:lm}, $\Prob_{n,0}(A) \le \sum_{m \in \calM_{\mathrm{act}}} \ofReal(e^{-\gamma t_m}) \le \ofReal(\alpha/C_0)\,\Kraft(\rho) \le \ofReal(\alpha)$.

For Type~II control, fix $s \in \calS$ and $\theta \in H_1(w_s, L, K\rho(s))$ where $K := K(\alpha, \beta, \kappa, B_{\mathrm{tail}})$. Note $K^2 > B_{\mathrm{tail}}$. Since $w_s \ge 1$, $\|\theta\|_2^2 \le \ofReal(L^2)$, so if $\rho(s)^2 > L^2 / B_{\mathrm{tail}}$ then $L^2 < K^2 \rho(s)^2 \le L^2$, impossible. Thus $\rho(s)^2 \le L^2 / B_{\mathrm{tail}}$, and~(H-2) yields $m^* \in \calM_{\mathrm{act}}$ with $s \in \calS_{m^*}(\rho)$ and $w_s(i) \ge L^2 / (B_{\mathrm{tail}} \rho(s)^2)$ for all $i \notin Q_{m^*}$. Consequently the tail energy satisfies $\sum_{i \notin Q_{m^*}} \theta_i^2 \le B_{\mathrm{tail}}\,\rho(s)^2$, leaving $\mu_{Q_{m^*}} := \sum_{i \in Q_{m^*}} \theta_i^2 \ge (K^2 - B_{\mathrm{tail}})\rho(s)^2$. Since $s \in \calS_{m^*}(\rho)$, $\delta \le t_{m^*} \le u_{m^*}(s, \rho) = \min\big(\frac{n^2\rho(s)^4}{2 K_{m^*}}, n\rho(s)^2\big)$. Together with $|Q_{m^*}| \le \kappa K_{m^*}$ from~(H-1), this implies
\[
  2\tau_{m^*} \le 4\!\left(\sqrt{\frac{\kappa\gamma}{2}} + \gamma\right)\rho(s)^2, \qquad
  \frac{4\sqrt{|Q_{m^*}|}}{\sqrt{\beta}\,n} \le \sqrt{\frac{8\kappa}{\beta\delta}}\,\rho(s)^2, \qquad
  \frac{32}{\beta n} \le \frac{32}{\beta\delta}\,\rho(s)^2.
\]
By~\eqref{eq:kraft-const}, $\mu_{Q_{m^*}} \ge (K^2 - B_{\mathrm{tail}})\rho(s)^2 \ge 2\tau_{m^*} + \frac{4\sqrt{|Q_{m^*}|}}{\sqrt{\beta}\,n} + \frac{32}{\beta n}$, so Lemma~\ref{lem:ncx2}(b) yields $\Prob_{n,\theta}(A^c) \le \Prob_{n,\theta}(\widehat{T}_{Q_{m^*}} \le \tau_{m^*}) \le \ofReal(\beta)$.

\emph{(c) General monotone instantiation.} Set $R_0 = \{0\}$, $R_m = \{2^{m-1}, \dots, 2^m - 1\}$ ($m \ge 1$), and $Q_m = \{0, \dots, 2^{m+1} - 1\}$. Then $|Q_0| = 2 \le 4 = 4|R_0|$ and $|Q_m| = 2^{m+1} = 4|R_m|$ ($m \ge 1$), giving~(H-1) with $\kappa = 4$. Whenever $\rho(s)^2 \le L^2$, the set $\{m \in \N : \rho(s)^2 a_{2^m - 1}^s \le L^2\}$ contains $0$ (as $a_0 = 1$) and is finite (as $a_j \to \infty$); letting $m^*$ be its maximum gives $s \in \calS_{m^*}(\rho)$ and, for every $j \notin Q_{m^*}$, $j \ge 2^{m^*+1} > 2^{m^*+1} - 1$, hence $a_j^s \ge a_{2^{m^*+1} - 1}^s > L^2/\rho(s)^2$, verifying~(H-2) with $B_{\mathrm{tail}} = 1$.

\emph{(d) Anisotropic instantiation.} With $R_{\bm} = \prod_{r=1}^d J_{m_r}$ and $Q_{\bm} = \prod_{r=1}^d C_{m_r}$ from Section~\ref{sec:aniso}, $|Q_{\bm}| \le 4^d |R_{\bm}|$ gives~(H-1) with $\kappa = 4^d$. Whenever $\rho(\bs)^2 \le L^2 / B_{\mathrm{tail}}$ ($B_{\mathrm{tail}} = 1$ for Def~(Max), $B_{\mathrm{tail}} = d$ for Def~(B)), set $m_r^* := \max\{m \in \N : \rho(\bs)^2 b_m^{s_r} \le L^2 / B_{\mathrm{tail}}\}$ (well-defined since $b_0 = 1$ and $b_m \to \infty$). On $R_{\bm^*}$, every coordinate has $(1 + k_r^2)^{s_r} \le b_{m_r^*}^{s_r} \le L^2 / (B_{\mathrm{tail}}\,\rho(\bs)^2)$, so $w_{\bs}^{\max}(k) \le L^2/\rho(\bs)^2$ (for $B_{\mathrm{tail}} = 1$) and $w_{\bs}^+(k) \le 1 + d(L^2 / (d\rho(\bs)^2) - 1) = L^2/\rho(\bs)^2 - (d - 1) \le L^2/\rho(\bs)^2$ (for $B_{\mathrm{tail}} = d$), giving $\bs \in \calS_{\bm^*}(\rho)$. For $k \notin Q_{\bm^*}$, some $r_0$ has $k_{r_0} \notin C_{m_{r_0}^*}$, so $1 + k_{r_0}^2 \ge b_{m_{r_0}^* + 1}$ and therefore $w_{\bs}^+(k) \ge w_{\bs}^{\max}(k) \ge b_{m_{r_0}^* + 1}^{s_{r_0}} > L^2 / (B_{\mathrm{tail}}\,\rho(\bs)^2)$, verifying~(H-2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonadapt}]
\emph{(a) General monotone ellipsoids.}
\emph{Upper bound:} For any $\rho > L$, $H_1(j \mapsto a_j^s, L, \rho) = \emptyset$ because $a_j^s \ge 1$, so the zero test gives $\rho_n^*(s) \le L$ and $(\rho_n^*(s))^2 \le C_{\mathrm{up}} L^2$. For any integer $D \ge 1$, let $B = \{0, \dots, D - 1\}$ and $\tau_D := \frac{2}{n}(\sqrt{D \log(1/\alpha)} + \log(1/\alpha))$. The deterministic test $\ind{\widehat{T}_B > \tau_D}$ has Type~I error $\le \alpha$ by Lemma~\ref{lem:lm}. For $\theta \in H_1(j \mapsto a_j^s, L, \rho)$, every $j \notin B$ has $a_j^s \ge a_D^s$, so $\mu_B \ge \rho^2 - L^2 a_D^{-s}$. Whenever $\rho^2 \ge L^2 a_D^{-s} + C_{\mathrm{up}}\sqrt{D}/n$, since $1 \le \sqrt{D}$ we get $\mu_B \ge 2\tau_D + \frac{4\sqrt{D}}{\sqrt{\beta}\,n} + \frac{32}{\beta n}$, so Lemma~\ref{lem:ncx2}(b) yields Type~II error $\le \beta$. Taking the infimum over $D \ge 1$ and using $C_{\mathrm{up}} > 1$ gives $(\rho_n^*(s))^2 \le C_{\mathrm{up}}\, r_n^2(s)$.

\emph{Small-signal regime ($n L^2 < \sqrt{2\delta}$):} Since $\delta < \log 5 < 2$, $\min(x^2/2, x) \ge \delta \iff x \ge \sqrt{2\delta}$ for $x \ge 0$. For any $\rho \in (0, L)$, the Rademacher vertices on the singleton block $B = \{0\}$ lie in $H_1(j \mapsto a_j^s, L, \rho)$ (since $a_0 = 1$), yet $\min((n\rho^2)^2/2, n\rho^2) < \delta$, contradicting Lemma~\ref{lem:lecam}(b). Hence $\rho_n^*(s) \ge L$, so $\rho_n^*(s) = L$ identically; and since $c_{\mathrm{low}} < 1$ and $r_n^2(s) \le L^2$, the lower bound $c_{\mathrm{low}} r_n^2(s) \le (\rho_n^*(s))^2$ holds automatically.

\emph{Main lower bound ($n L^2 \ge \sqrt{2\delta}$):} Set $c_1 := \sqrt{2\delta} \in (0, 2)$ and $\mathcal{D} := \{D \ge 1 : L^2 a_{D-1}^{-s} \ge c_1 \sqrt{D} / n\}$. Then $1 \in \mathcal{D}$ and every $D \in \mathcal{D}$ satisfies $D \le (n L^2 / c_1)^2$, so $D_0 := \max \mathcal{D} \ge 1$ exists. Put $\rho_0^2 := c_1 \sqrt{D_0} / n \le L^2 a_{D_0 - 1}^{-s}$. For every $\rho \in (0, \rho_0)$, the Rademacher vertices on $B = \{0, \dots, D_0 - 1\}$ lie in $H_1(j \mapsto a_j^s, L, \rho)$ and satisfy $n^2 \rho^4 / (2 D_0) < c_1^2 / 2 = \delta$, so Lemma~\ref{lem:lecam}(b) implies $(\rho_n^*(s))^2 \ge \rho_0^2$. Because $D_0 + 1 \notin \mathcal{D}$, we have $L^2 a_{D_0}^{-s} < c_1 \sqrt{D_0 + 1} / n \le c_1 \sqrt{2 D_0} / n$, whence
\[
  r_n^2(s) \le L^2 a_{D_0}^{-s} + \frac{\sqrt{D_0}}{n} \le \frac{(c_1 \sqrt{2} + 1)\sqrt{D_0}}{n} = \left(\sqrt{2} + \frac{1}{\sqrt{2\delta}}\right) \rho_0^2 = c_{\mathrm{low}}(\alpha, \beta)^{-1}\,\rho_0^2 \le c_{\mathrm{low}}(\alpha, \beta)^{-1}\,(\rho_n^*(s))^2.
\]

\emph{(b) Uniform anisotropic Sobolev rates.} Fix $d \ge 1$ and $\bs \in (0, \infty)^d$. For $\Lambda \ge 1$, set $N_{\bs}(\Lambda) := |\{k \in \Z^d : w_{\bs}^{\max}(k) \le \Lambda\}|$. Because $w_{\bs}^{\max}(k) \le \Lambda \iff \forall r,\ |k_r| \le \lfloor \sqrt{\Lambda^{1/s_r} - 1} \rfloor$, we have $N_{\bs}(\Lambda) = \prod_{r=1}^d F_r(\Lambda)$ with $F_r(\Lambda) := 2\lfloor \sqrt{u_r - 1} \rfloor + 1$ and $u_r := \Lambda^{1/s_r} \ge 1$. Checking $1 \le u_r < 2$ (where $F_r = 1 \in [\frac{1}{\sqrt{2}}\sqrt{u_r}, 3\sqrt{u_r}]$) and $u_r \ge 2$ (where $u_r - 1 \ge u_r / 2$ and $2\lfloor x \rfloor + 1 \ge x$ give $\frac{1}{\sqrt{2}}\sqrt{u_r} \le F_r \le 2\sqrt{u_r} + 1 \le 3\sqrt{u_r}$) yields the zero-restriction product sandwich
\begin{equation}\label{eq:aniso-sandwich}
  2^{-d/2}\, \Lambda^{\frac{d}{2\sbar}} \;\le\; N_{\bs}(\Lambda) \;\le\; 3^d\, \Lambda^{\frac{d}{2\sbar}} \qquad (\forall\,\Lambda \ge 1).
\end{equation}
Sorting $\{w_{\bs}^{\max}(k) : k \in \Z^d\}$ into a non-decreasing sequence $1 = a_0(\bs) \le a_1(\bs) \le \dots \to \infty$ (isometrically preserving $\rho_n^*$ by relabeling) and applying part~(a) at exponent $1$ gives $(\rho_n^*(w_{\bs}^{\max}))^2 \in [c_{\mathrm{low}} r_n^2, C_{\mathrm{up}} r_n^2]$. When $n L^2 \ge 1$, put $\Lambda_* := (n L^2)^{\frac{4\sbar}{4\sbar + d}} \ge 1$. Choosing $D := N_{\bs}(\Lambda_*) \ge 1$ forces $a_D(\bs) > \Lambda_*$ and $D \le 3^d \Lambda_*^{d/(2\sbar)}$ by~\eqref{eq:aniso-sandwich}, so
\[
  r_n^2 \le \frac{L^2}{\Lambda_*} + \frac{3^{d/2} \Lambda_*^{d/(4\sbar)}}{n} = (1 + 3^{d/2})\, \mathrm{rate}(n, L, \bs).
\]
Conversely, for any $D \ge 1$, every $\varepsilon \in (0, a_D(\bs) - 1)$ (if $a_D(\bs) > 1$) satisfies $N_{\bs}(a_D(\bs) - \varepsilon) \le D$, so~\eqref{eq:aniso-sandwich} and $\varepsilon \to 0^+$ yield $D \ge 2^{-d/2} a_D(\bs)^{d/(2\sbar)}$ (trivially true if $a_D(\bs) = 1$). Splitting on $a_D(\bs) \le \Lambda_*$ versus $a_D(\bs) > \Lambda_*$ gives $L^2 a_D(\bs)^{-1} + \sqrt{D}/n \ge 2^{-d/4} \mathrm{rate}(n, L, \bs) \le L^2$, hence $r_n^2 \ge 2^{-d/4}\mathrm{rate}(n, L, \bs)$. When $n L^2 < 1$, $\sqrt{D}/n \ge 1/n > L^2$ for all $D \ge 1$, so $r_n^2 = L^2$.

Finally, $w_{\bs}^{\max} \le w_{\bs}^+ \le d\, w_{\bs}^{\max}$ implies $\calE(w_{\bs}^+, L) \subseteq \calE(w_{\bs}^{\max}, L)$ (yielding the identical upper bound for $w_{\bs}^+$) and $\calE(w_{\bs}^{\max}, L / \sqrt{d}) \subseteq \calE(w_{\bs}^+, L)$, which scales the lower-bound proxy $r_n^2$ by at least $1/d$ (both for $n L^2 \ge 1$ and $n L^2 < 1$).
\end{proof}

\section{Noncompact Isotropic Adaptive Rates on $\calS = (0, \infty)$}\label{sec:noncompact}

\subsection{Elementary Discrete-Cube $\Z^d$ Lattice Geometry}\label{subsec:lattice}

Following \code{Proof.lean} (\code{latBall\_ratio\_le}, \code{isoSeq\_sandwich}, \code{isoSeq\_doubling}), we obtain all needed $\Z^d$ lattice-point bounds purely combinatorially without Haar measure or the ball-volume formula $\omega_d$. For $R \ge 0$, define $N(R) := |\{k \in \Z^d : \|k\|_2 \le R\}|$ and $N^\circ(R) := |\{k \in \Z^d : \|k\|_2 < R\}|$.

\begin{lemma}[Discrete-cube lattice ratio, global sandwich, and $q = 1$ doubling]\label{lem:lattice}
Fix $d \ge 1$ and let $1 = a_0^{(d)} \le a_1^{(d)} \le \dots$ be the sorted sequence of $1 + \|k\|_2^2$ ($k \in \Z^d$).
\begin{enumerate}[label=(\alph*),leftmargin=*,nosep]
  \item \emph{Elementary discrete-cube ratio:} For all $R_1 > \sqrt{d}/2$ and $R_2 \ge 0$,
  \[
    N(R_2)\cdot \left(R_1 - \frac{\sqrt{d}}{2}\right)^d \;\le\; N^\circ(R_1)\cdot \left(R_2 + \frac{\sqrt{d}}{2}\right)^d.
  \]
  \item \emph{Global polynomial sandwich:} For every $D \ge 1$, $\frac{1}{9} D^{2/d} \le a_{D-1}^{(d)} \le 5 d\, D^{2/d}$.
  \item \emph{Exact $q = 1$ doubling:} Put $R_0 := \frac{4 d \sqrt{d}}{\log 2}$ and $m_{\min}(d) := \lceil d \log_2(2 R_0 + 1) \rceil + 1$. Then for every $m \ge m_{\min}(d)$,
  \[
    a_{2^{m+1} - 1}^{(d)} \;>\; \left(1 + \frac{\log 2}{2 d}\right) a_{2^m - 1}^{(d)}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $A := R_2 + \sqrt{d}/2 > 0$ and $B := R_1 - \sqrt{d}/2 > 0$. Take any integers $p, q \ge 1$ satisfying $q A < p B$, and define the discrete cubes $C_q := \{-q, \dots, q - 1\}^d$ ($|C_q| = (2q)^d$) and $C_p := \{-p, \dots, p - 1\}^d$ ($|C_p| = (2p)^d$). Set $R_{\mathrm{big}} := 2 q A$. First, the map $(k, c) \mapsto 2 q k + c$ is injective on $B_2(R_2) \cap \Z^d \times C_q$ and satisfies $\|2 q k + c\|_2 \le 2 q \|k\|_2 + \|c\|_2 \le 2 q R_2 + q\sqrt{d} = R_{\mathrm{big}}$, yielding $N(R_2) (2q)^d \le N(R_{\mathrm{big}})$. Second, every $x \in \Z^d$ with $\|x\|_2 \le R_{\mathrm{big}}$ decomposes uniquely via Euclidean division as $x = 2 p k + c$ with $c \in C_p$; then $\|2 p k\|_2 \le \|x\|_2 + \|c\|_2 \le 2 q A + p\sqrt{d} < 2 p B + p\sqrt{d} = 2 p R_1$, so $\|k\|_2 < R_1$ and $N(R_{\mathrm{big}}) \le N^\circ(R_1) (2p)^d$. Canceling $2^d$ gives $N(R_2) q^d \le N^\circ(R_1) p^d$ whenever $A/B < p/q$; letting $p/q \downarrow A/B$ proves~(a).

(b) Let $R := \sqrt{a_{D-1}^{(d)} - 1}$. For $D = 1$, $a_0^{(d)} = 1 \in [1/9, 5d]$. For $D \ge 2$, $R \ge 1$ and $D \le N(R) \le (2R + 1)^d \le (3R)^d$, so $a_{D-1}^{(d)} > R^2 \ge \frac{1}{9} D^{2/d}$. Conversely, the cube $[-\lceil D^{1/d} \rceil, \lceil D^{1/d} \rceil]^d \cap \Z^d$ has $(2\lceil D^{1/d}\rceil + 1)^d > D$ points, each satisfying $1 + \|k\|_2^2 \le 1 + d \lceil D^{1/d} \rceil^2 \le 1 + 4 d D^{2/d} \le 5 d D^{2/d}$, hence $a_{D-1}^{(d)} \le 5 d D^{2/d}$.

(c) For $m \ge m_{\min}(d)$, $2^m > (2 R_0 + 1)^d \ge N(R_0)$, so $R_1 := \sqrt{a_{2^m - 1}^{(d)} - 1} > R_0$. Set $R_2 := \sqrt{a_{2^{m+1} - 1}^{(d)} - 1}$. By sorted enumeration, $N^\circ(R_1) \le 2^m - 1 < 2^m$ and $2 \cdot 2^m \le N(R_2)$. Applying part~(a) and dividing by $2^m$ gives $2(R_1 - \sqrt{d}/2)^d < (R_2 + \sqrt{d}/2)^d$, so $R_2 + \sqrt{d}/2 > 2^{1/d}(R_1 - \sqrt{d}/2)$. Using $2^{1/d} \ge 1 + \frac{\log 2}{d}$ and $\frac{\sqrt{d}}{2} = \frac{\log 2}{8 d} R_0 < \frac{\log 2}{8 d} R_1$:
\[
  R_2 > \left[\left(1 + \frac{\log 2}{d}\right)\left(1 - \frac{\log 2}{8 d}\right) - \frac{\log 2}{8 d}\right] R_1 > \left(1 + \frac{\log 2}{2 d}\right) R_1.
\]
Squaring gives $R_2^2 > (1 + \frac{\log 2}{d}) R_1^2$; since $a_{2^m - 1}^{(d)} = 1 + R_1^2 > 2$, adding $1$ yields $a_{2^{m+1} - 1}^{(d)} > (1 + \frac{\log 2}{2 d}) a_{2^m - 1}^{(d)}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:noncompact}}\label{subsec:noncompact-proof}

\begin{proof}[Proof of Theorem~\ref{thm:noncompact}]
\emph{(a) Infinite-horizon telescoping test.}
By Lemma~\ref{lem:lm} and Lemma~\ref{lem:elem}(d),
\[
  \Prob_{n,0}\big(A^{\mathrm{tele}}_{n,\alpha}\big) \le \sum_{m=0}^\infty \ofReal\!\left(\frac{\alpha}{(m+1)(m+2)}\right) = \ofReal(\alpha).
\]
For every $m \in \N$, $(m + 1)(m + 2) \le e^{2m + 1} \le e^{2 \cdot 2^m}$, so $t_m \le (\log(1/\alpha) + 2)\, 2^m$, which gives $t_m \le \sqrt{\log(1/\alpha) + 2}\,\sqrt{2^m t_m}$. Since $t_m > \log 2$ and $2^m \ge 1$, Lemma~\ref{lem:ncx2}(b) shows that the test achieves Type~II error $\le \beta$ at any radius $\rho > 0$ satisfying, for some $m \in \N$,
\begin{equation}\label{eq:tele-suff}
  \rho^2 \ge L^2 a_{2^m}^{-s} + C_{\mathrm{tele}}(\alpha, \beta)\,\frac{\sqrt{2^m t_m}}{n},
  \qquad C_{\mathrm{tele}} := 4 + 4\sqrt{\log(1/\alpha) + 2} + \frac{4}{\sqrt{\beta \log 2}} + \frac{32}{\beta\sqrt{\log 2}}.
\end{equation}
If $n L^2 < \sqrt{2\delta}$, Theorem~\ref{thm:nonadapt}(a) gives $\rho_n^*(s) = L$, so every claim holds vacuously for any multiplier $> 1$. Assume now $n L^2 \ge \sqrt{2\delta}$, and let $D_0 \ge 1$ be the oracle integer from the proof of Theorem~\ref{thm:nonadapt}(a), satisfying $(\rho_n^*(s))^2 \ge \sqrt{2\delta}\sqrt{D_0}/n$, $L^2 a_{D_0}^{-s} < \sqrt{2}(\rho_n^*(s))^2$, and $D_0 \le (n L^2)^2 / (2\delta)$. Set $m_0 := \lceil \log_2 D_0 \rceil$ (so $D_0 \le 2^{m_0} < 2 D_0$) and $t := t_{m_0}$.

\emph{(ii) Uniform bound:} Evaluating~\eqref{eq:tele-suff} at $m = m_0$ gives $a_{2^{m_0}}^{-s} \le a_{D_0}^{-s}$ and
\[
  L^2 a_{2^{m_0}}^{-s} + C_{\mathrm{tele}} \frac{\sqrt{2^{m_0} t_{m_0}}}{n} \le \left(\sqrt{2} + \frac{C_{\mathrm{tele}}}{\sqrt{\delta}} \sqrt{t_{m_0}}\right) (\rho_n^*(s))^2.
\]
Since $m_0 \le 1 + 2\log_2(\max(1, n L^2)) + \max(0, \log_2(1/(2\delta)))$, we have $t_{m_0} \le C'(\alpha, \beta)(1 + \log(1 + \log_+(n L^2)))$, giving~(ii) with $C_{\mathrm{unif}}(\alpha, \beta)$ independent of $s, d, L, n, a$.

\emph{(iii) Large-$s$ collapse:} When $a_1 \ge 2$ and $s \ge \log_2(n L^2 / \sqrt{2\delta})$, every $D \ge 2$ satisfies $L^2 a_{D-1}^{-s} \le L^2 2^{-s} \le \sqrt{2\delta}/n < \sqrt{2\delta}\sqrt{D}/n$, forcing $D_0 = 1$, $m_0 = 0$, and $t_{m_0} = \log(2/\alpha)$, giving~(iii) with $C_{\mathrm{large}}(\alpha, \beta) = O_{\alpha,\beta}(1)$.

\emph{Sharp $\Z^d$ three-case bootstrap:} Now specialize to $a = a^{(d)}$. By Lemma~\ref{lem:lattice}(b), $\frac{1}{9} D_0^{2/d} \le a_{D_0 - 1}^{(d)}$, and the oracle condition $(a_{D_0 - 1}^{(d)})^s \sqrt{D_0} \le n L^2 / \sqrt{2\delta}$ yields
\[
  D_0 \le 9^{\frac{2 s d}{4s + d}} \left(\frac{n L^2}{\sqrt{2\delta}}\right)^{\frac{2d}{4s + d}} \le 3^d \left(\frac{n L^2}{\sqrt{2\delta}}\right)^{\frac{2d}{4s + d}}
\]
(since $\frac{2 s d}{4s + d} \le \frac{d}{2}$ with zero $s$-blow-up). Taking $\log_2$ gives $m_0 + 2 \le B_m(\alpha, \beta, d)\big(1 + \frac{d\log_+(n L^2)}{4s + d}\big)$ and hence $t = t_{m_0} \le C_1(\alpha, \beta, d)\big[1 + \log\big(1 + \frac{d\log_+(n L^2)}{4s + d}\big)\big]$. It therefore suffices to bound the squared radius ratio by $M(\alpha, \beta, d) \max(1, t)^{\frac{2s}{4s + d}}$. Put $D_1 := \lceil D_0 t^{-\frac{d}{4s+d}} \rceil$ and split into three exhaustive cases:
\begin{itemize}[leftmargin=*]
  \item \emph{Case~1 ($t \le e$ or $s \ge d\log t$):} Evaluate at $m = m_0$. If $t \le e$, $\sqrt{t} \le \sqrt{e} \max(1, t)^{\frac{2s}{4s+d}}$. If $t > e$ and $s \ge d\log t$, then $t^{1/2} / t^{\frac{2s}{4s+d}} = \exp\big(\frac{d\log t}{2(4s+d)}\big) \le e^{1/8}$.
  \item \emph{Case~2 ($t > e$, $s < d\log t$, and $D_1 < \max(5, (5d)^d \max(1, s)^d)$):} Since $t > e$, $\max(1, s) \le d t$, so $D_0 \le D_1 t^{\frac{d}{4s+d}} \le C_d t^{d+1}$, giving $m_0 + 2 \le U_d + (d + 1)\log_2 t \le U_d + 2(d + 1) t$. Substituting into $t \le \log(1/\alpha) + 2\log(m_0 + 2)$ and using $2\log t \le \frac{1}{2} t + 4\log 2$ yields an explicit self-bounding cap $t \le T_{\mathrm{boot}}(\alpha, d)$; evaluating at $m = m_0$ gives an $O_{\alpha,\beta,d}(1)$ ratio.
  \item \emph{Case~3 ($t > e$, $0 < s < d\log t$, and $D_1 \ge \max(5, (5d)^d \max(1, s)^d)$):} Set $m_1 := \lceil \log_2 D_1 \rceil \le m_0$ (so $t_{m_1} \le t$ and $D_1 \le 2^{m_1} < 4 D_0 t^{-\frac{d}{4s+d}}$). Let $R_0 := \sqrt{a_{D_0}^{(d)} - 1}$ and $R_1 := \sqrt{a_{D_1}^{(d)} - 1}$. By Lemma~\ref{lem:lattice}(b), $(5 d \max(1, s))^d \le D_1 < D_1 + 1 \le (3 R_1)^d$, so $\varepsilon_1 := \frac{\sqrt{d}/2}{R_1} \le \frac{1}{3\max(1, s)} \le \frac{1}{3}$. Applying Lemma~\ref{lem:lattice}(a) to $(R_0, R_1)$ with $D_1 \le N(R_1)$ and $N^\circ(R_0) \le D_0$ yields
  \[
    \frac{R_0 - \sqrt{d}/2}{R_1 + \sqrt{d}/2} \le \left(\frac{D_0}{D_1}\right)^{1/d} \implies \frac{R_0}{R_1} \le \frac{1 + \varepsilon_1}{1 - \varepsilon_1}\left(\frac{D_0}{D_1}\right)^{1/d} \le (1 + 3\varepsilon_1)\left(\frac{D_0}{D_1}\right)^{1/d}.
  \]
  Because $1 \le R_1 \le R_0$ implies $a_{D_0}^{(d)} / a_{D_1}^{(d)} = (1 + R_0^2)/(1 + R_1^2) \le (R_0/R_1)^2$, raising to power $s$ and using $1 + 3\varepsilon_1 \le e^{3\varepsilon_1}$, $6 s \varepsilon_1 \le 2$, and $D_0 / D_1 \le t^{\frac{d}{4s+d}}$ gives the exact spectral ratio bound
  \[
    \left(\frac{a_{D_0}^{(d)}}{a_{D_1}^{(d)}}\right)^s \le e^2\, t^{\frac{2s}{4s+d}}.
  \]
  Evaluating~\eqref{eq:tele-suff} at $m = m_1$ (using $a_{2^{m_1}}^{-s} \le a_{D_1}^{-s} = (a_{D_0}/a_{D_1})^s a_{D_0}^{-s}$, $t_{m_1} \le t$, and $\frac{1}{2}(1 - \frac{d}{4s+d}) = \frac{2s}{4s+d}$) gives
  \[
    L^2 (a_{2^{m_1}}^{(d)})^{-s} + C_{\mathrm{tele}}\frac{\sqrt{2^{m_1} t_{m_1}}}{n} \le \left(\sqrt{2}\, e^2 + \frac{\sqrt{2}\, C_{\mathrm{tele}}}{\sqrt{\delta}}\right) t^{\frac{2s}{4s+d}} (\rho_n^*(s))^2.
  \]
\end{itemize}

\emph{(b) Kraft Pareto frontier.} At any fixed $s_0 > 0$, Theorem~\ref{thm:nonadapt}(a) provides a deterministic single-block test $A_{\mathrm{or}}$ at Type~I level $\alpha / 2$ achieving Type~II error $\le \beta$ at radius $(\sqrt{C_{\mathrm{up}}(\alpha/2, \beta) / c_{\mathrm{low}}(\alpha, \beta)} + 1)\rho_n^*(s_0)$ (choosing $D \ge 1$ near-minimizing $r_n^2(s_0)$). Taking $A := A_{\mathrm{or}} \cup A^{\mathrm{tele}}_{n, \alpha/2}$ gives Type~I error $\le \alpha/2 + \alpha/2 = \alpha$ and the claimed profile.

\emph{(c) Sharp noncompact lower bound.} Let $c_n : (0, \infty) \to (0, C]$ be achievable on $(0, \infty)$; assume without loss of generality $1 \le C \le (\log\log(n L^2))^{1/4}$. Set $\rho(s) := C \rho_n^*(s)$, $\lambda_d := 1 + \frac{\log 2}{2 d}$, $B_C := 2\sqrt{2}\, C^2 C_{\mathrm{up}}(\alpha, \beta)$, and $S_0 := \max\big(1, \frac{\log B_C}{\log \lambda_d}\big)$. For every $m \ge m_{\min}(d)$ satisfying $B_C \sqrt{2^m} (a_{2^m - 1}^{(d)})^{S_0} \le n L^2$, define
\[
  s_m := \frac{\log\big(n L^2 / (B_C \sqrt{2^m})\big)}{\log a_{2^m - 1}^{(d)}} \ge S_0 > 0,
\]
so $L^2 (a_{2^m - 1}^{(d)})^{-s_m} = B_C \sqrt{2^m} / n$. By Lemma~\ref{lem:lattice}(c), $a_{2^{m+1} - 1}^{(d)} > \lambda_d a_{2^m - 1}^{(d)}$, whence $\lambda_d^{-s_m} \le \lambda_d^{-S_0} \le B_C^{-1}$ implies $L^2 (a_{2^{m+1}}^{(d)})^{-s_m} \le \sqrt{2^m}/n$. Evaluating $r_n^2(s_m)$ at $D = 2^{m+1}$ gives $r_n^2(s_m) \le (1 + \sqrt{2})\sqrt{2^m}/n < 2\sqrt{2}\sqrt{2^m}/n$. By Theorem~\ref{thm:nonadapt}(a),
\[
  \rho(s_m)^2 = C^2 (\rho_n^*(s_m))^2 \le C^2 C_{\mathrm{up}} r_n^2(s_m) \le B_C \frac{\sqrt{2^m}}{n} = L^2 (a_{2^m - 1}^{(d)})^{-s_m}.
\]
Thus $s_m \in \calS_m(\rho)$ on the shell $R_m = \{2^{m-1}, \dots, 2^m - 1\}$ ($2 K_m = 2^m$) with $u_m(s_m, \rho) \le n^2 \rho(s_m)^4 / 2^m \le B_C^2 = 8 C_{\mathrm{up}}^2 C^4$. Using $a_{2^m - 1}^{(d)} \le 5 d \cdot 2^{2m/d}$ (Lemma~\ref{lem:lattice}(b)) and $\log \lambda_d \ge \frac{\log 2}{4 d}$, we get $2 S_0 / d = O_{\alpha,\beta}(\log\log\log(n L^2))$ (independent of $d$), so the count $N_{\mathrm{shells}}$ of valid shells satisfies $\log(1 + N_{\mathrm{shells}} / C_0) \ge \frac{1}{2}\log\log(n L^2)$ for $n L^2 \ge N_0(\alpha, \beta, d)$. Theorem~\ref{thm:kraft}(c) gives $N_{\mathrm{shells}} / (\exp(8 C_{\mathrm{up}}^2 C^4) - 1) \le C_0$, yielding $8 C_{\mathrm{up}}^2 C^4 \ge \frac{1}{2}\log\log(n L^2)$, i.e., $C \ge (16 C_{\mathrm{up}}^2)^{-1/4}(\log\log(n L^2))^{1/4}$.

\emph{(d) Sharp compact-interval lower bound.} Put $y := \log(n L^2)$, $\eta := s_+ / \log y$ (for $y$ large enough that $\eta \le (s_+ - s_-)/2$), $C_1 := C_{\mathrm{up}}(\alpha, \beta)(1 + (5 d)^{s_+} + 1)$ (from Lemma~\ref{lem:lattice}(b) so $(\rho_n^*(s))^2 \le C_1 L^{\frac{2d}{4s+d}} n^{-\frac{4s}{4s+d}}$ on $[s_-, s_+]$), and assume $1 \le C < \log y$. Consider the strictly decreasing continuous map $\Phi(s) := \frac{4}{4s + d} y - \frac{\log(C_1 C^2)}{s}$ on $[s_+ - \eta, s_+]$. For every integer shell $m \in [M_{\mathrm{lo}}, M_{\mathrm{hi}}]$ where $M_{\mathrm{lo}} := \max(1, \lceil \frac{d}{2\log 2}(\Phi(s_+) + \log 9) \rceil)$ and $M_{\mathrm{hi}} := \lfloor \frac{d}{2\log 2}(\Phi(s_+ - \eta) - \log_+(5d)) \rfloor$, Lemma~\ref{lem:lattice}(b) ensures $\Phi(s_+) \le \log a_{2^m - 1}^{(d)} \le \Phi(s_+ - \eta)$. By the Intermediate Value Theorem there exists $s_m \in [s_+ - \eta, s_+]$ solving $\log a_{2^m - 1}^{(d)} = \Phi(s_m)$, equivalently $C_1 C^2 L^{\frac{2d}{4 s_m + d}} n^{-\frac{4 s_m}{4 s_m + d}} = L^2 (a_{2^m - 1}^{(d)})^{-s_m}$, so $s_m \in \calS_m(\rho)$. Moreover, $a_{2^m - 1}^{(d)} \le 5 d \cdot 2^{2m/d}$ yields $2^m \ge (5d)^{-d/2} (n L^2)^{\frac{2d}{4 s_m + d}} (C_1 C^2)^{-\frac{d}{2 s_m}}$, and hence
\[
  u_m(s_m, \rho) \le \frac{n^2 \rho(s_m)^4}{2^m} \le (5d)^{d/2} C_1^{2 + \frac{d}{2 s_-}} C^{\frac{d}{s_m} - \frac{d}{s_+}} C^{\frac{4 s_+ + d}{s_+}} \le C_2\, C^{\frac{4 s_+ + d}{s_+}},
\]
because $0 \le \frac{d}{s_m} - \frac{d}{s_+} \le \frac{d\eta}{s_- s_+} = \frac{d}{s_- \log y}$ bounds $C^{d/s_m - d/s_+} \le e^{2 d / s_-}$. Meanwhile, $\Phi(s_+ - \eta) - \Phi(s_+) \ge \frac{4 s_+}{(4 s_+ + d)^2} \frac{y}{\log y} - O(\log\log y)$ implies $M_{\mathrm{hi}} - M_{\mathrm{lo}} + 1 \ge c' y^{3/4}$ for $y \ge Y_1$. Theorem~\ref{thm:kraft}(c) gives $C_2 C^{\frac{4 s_+ + d}{s_+}} \ge \log(1 + c' y^{3/4} / C_0) \ge \frac{1}{2}\log y = \frac{1}{2}\log\log(n L^2)$ for $n L^2 \ge N_1$, completing the proof.
\end{proof}

\begin{remark}[Genuine $d$-dependence of $C_{\mathrm{iso}}(\alpha, \beta, d)$ (numerical observation; not formalized in Lean)]\label{rem:w1-d-dep}
In the sharp $s$-dependent upper bound of Theorem~\ref{thm:noncompact}(a), the constant $C_{\mathrm{iso}}(\alpha, \beta, d)$ appears to depend genuinely on $d$: as observed numerically (not proved) in \code{verify\_ce.py} (Witness~1; companion repository \companionrepo), on $\Z^d$ at $d = 2^{k-1}$, $n = d^2$, $L = 1$, $s = 1.2(k - 1)$, the bracketed factor $[1 + \log(1 + \frac{d\log_+(n L^2)}{4s + d})]^{s/(4s+d)} \to 1$, whereas the dyadic telescoping test appears to incur an inflation $\Omega((\log\log d)^{1/4}) \to \infty$ (while a $5$-shell Euclidean-norm test appears numerically to achieve $O_{\alpha,\beta}(1)$ uniformly over all $s > 0$ at $n = d^2$). By contrast, the uniform bound $C_{\mathrm{unif}}(\alpha, \beta)(1 + \log(1 + \log_+(n L^2)))^{1/4}$ and large-$s$ constant $C_{\mathrm{large}}(\alpha, \beta)$ are strictly independent of $d$.
\end{remark}

\section{Anisotropic Sobolev Adaptive Rates and Growing-$d$ Kraft Budget}\label{sec:aniso}

Fix $d \ge 1$. For $m \in \N$, define the 1D dyadic frequency shells, testing windows, and spectral caps:
\begin{align*}
  J_0 &:= \{0\}, & J_m &:= \{k \in \Z : 2^{m-1} \le |k| < 2^m\} \quad (m \ge 1), \\
  C_0 &:= \{0\}, & C_m &:= \{k \in \Z : |k| < 2^{m+1}\} \quad (m \ge 1), \\
  b_0 &:= 1, & b_m &:= 1 + (2^m - 1)^2 \quad (m \ge 1).
\end{align*}
One checks directly that $\{J_m\}_{m \ge 0}$ partitions $\Z$, $|J_m| = 2^m$ for all $m \ge 0$, $|C_0| = 1 = |J_0|$ and $|C_m| = 2^{m+2} - 1 \le 4|J_m|$ ($m \ge 1$), $\max_{k \in J_m} (1 + k^2) = b_m$, $\min_{k \notin C_m} (1 + k^2) \ge b_{m+1}$, and $2^{2m-2} \le b_m \le 2^{2m}$ ($m \ge 1$). For $\bm \in \N^d$, set $S(\bm) := \sum_{r=1}^d m_r$, $R_{\bm} := \prod_{r=1}^d J_{m_r}$ (pairwise disjoint, $|R_{\bm}| = 2^{S(\bm)}$), and $Q_{\bm} := \prod_{r=1}^d C_{m_r}$ ($|R_{\bm}| \le |Q_{\bm}| \le 4^d |R_{\bm}|$).

\begin{proof}[Proof of Theorem~\ref{thm:aniso}]
\emph{(a) Single infinite-horizon shell-stratified test.}
Since $\N^d$ is countable and each $\widehat{T}_{Q_{\bm}}$ is Borel-measurable, $A^{\mathrm{shell}}_{d,n,\alpha}$ in~\eqref{eq:shell-region} is measurable. By Lemma~\ref{lem:lm} and Lemma~\ref{lem:elem}(d)--(e),
\[
  \Prob_{n,0}\big(A^{\mathrm{shell}}_{d,n,\alpha}\big) \le \sum_{S=0}^\infty \sum_{\bm : S(\bm) = S} \ofReal\!\left(\frac{\alpha}{(S+1)(S+2)\binom{S+d-1}{d-1}}\right) = \sum_{S=0}^\infty \ofReal\!\left(\frac{\alpha}{(S+1)(S+2)}\right) = \ofReal(\alpha).
\]
Using $\binom{S+d-1}{d-1} \le 2^{S+d-1}$, $(S+1)(S+2) \le 2 e^{2S}$, and $1, S \le 2^S$, we obtain universal sub-Gaussian domination for all $\bm \in \N^d$:
\begin{align*}
  t_{\bm}^{\mathrm{shell}}
    &\le \log(1/\alpha) + (1 + 2S) + (S + d)
     = \log(1/\alpha) + d + 1 + 3 S(\bm) \\
    &\le \big(\log(1/\alpha) + d + 4\big)\, 2^{S(\bm)}
     \le \big(\log(1/\alpha) + d + 4\big)\, |Q_{\bm}|.
\end{align*}
Hence $t_{\bm}^{\mathrm{shell}} \le \sqrt{\log(1/\alpha) + d + 4}\,\sqrt{|Q_{\bm}| t_{\bm}^{\mathrm{shell}}}$; since $t_{\bm}^{\mathrm{shell}} \ge \log 2$, Lemma~\ref{lem:ncx2}(b) guarantees Type~II error $\le \beta$ at radius $\rho > 0$ whenever $\rho^2 \ge L^2 / \Lambda_{\bm} + C_2(\alpha, \beta, d)\sqrt{|Q_{\bm}| t_{\bm}^{\mathrm{shell}}}/n$ for some $\bm \in \N^d$, where $\Lambda_{\bm} := \inf_{k \notin Q_{\bm}} w_{\bs}(k)$.

For the uniform rate bound (for either $w_{\bs}^{\max}$ or $w_{\bs}^+$), if $n L^2 < 1$ then $\rho_n^*(\bs) \ge \sqrt{c_{\mathrm{low}}/d}\, L$ (Theorem~\ref{thm:nonadapt}(b)) makes the bound trivial. If $1 \le n L^2 < \sqrt{\max(1, T_{\max})}$, Theorem~\ref{thm:nonadapt}(b) gives $(\rho_n^*(\bs))^2 \ge c_d L^2 (n L^2)^{-\frac{4\sbar}{4\sbar+d}} \ge c_d L^2 \max(1, T_{\max})^{-\frac{2\sbar}{4\sbar+d}}$, so any radius $> L$ suffices. Otherwise $n L^2 \ge \sqrt{\max(1, T_{\max})}$; set $\Lambda := (n L^2 / \sqrt{\max(1, T_{\max})})^{\frac{4\sbar}{4\sbar+d}} \ge 1$ and $m_r := \max\{m \ge 0 : b_m^{s_r} \le \Lambda\}$. For every $k \notin Q_{\bm}$, some $r_0$ has $k_{r_0} \notin C_{m_{r_0}}$, so $w_{\bs}^+(k) \ge w_{\bs}^{\max}(k) \ge b_{m_{r_0}+1}^{s_{r_0}} > \Lambda$, giving $\Lambda_{\bm} \ge \Lambda$ for \emph{both} norms without an extra factor $d$. Since $b_m \ge 2^{2m-2}$ ($m \ge 1$), $2^{m_r} \le 2 \Lambda^{\frac{1}{2 s_r}}$ for all $r$, whence $2^{S(\bm)} \le 2^d \Lambda^{\frac{d}{2\sbar}} \le 2^d (n L^2)^2$, so $S(\bm) \le S_{\max}$, $t_{\bm}^{\mathrm{shell}} \le T_{\max}$, and $|Q_{\bm}| \le 4^d 2^{S(\bm)} \le 8^d \Lambda^{\frac{d}{2\sbar}}$. Evaluating at $\bm$ yields
\[
  \frac{L^2}{\Lambda} + C_2 8^{d/2} \frac{\sqrt{\Lambda^{\frac{d}{2\sbar}} \max(1, T_{\max})}}{n} = (1 + C_2 8^{d/2})\, \max(1, T_{\max})^{\frac{2\sbar}{4\sbar+d}}\, \mathrm{rate}(n, L, \bs).
\]
Dividing by Theorem~\ref{thm:nonadapt}(b) proves the $T_{\max}$ bound, and Lemma~\ref{lem:elem}(e) gives $T_{\max} \le C''(\alpha, d)(1 + d\log(1 + \log_+(n L^2)))$.

For the $d$-independent large-$\bs$ collapse, evaluate directly at $\bm = \mathbf{0}$: $|Q_{\mathbf{0}}| = 1$ and $t_{\mathbf{0}}^{\mathrm{shell}} = \log(2/\alpha)$ are independent of $d$. When $n L^2 < \sqrt{2\delta}$, applying the singleton Rademacher block $\{0\}$ gives $\rho_n^*(\bs) = L$ for both norms, so any $C_{\mathrm{large}} > 1$ suffices. When $n L^2 \ge \sqrt{2\delta}$ and $\min_r s_r \ge \log_2(n L^2 / \sqrt{2\delta})$, every $k \neq 0$ satisfies $w_{\bs}^+(k) \ge w_{\bs}^{\max}(k) \ge 2^{\min_r s_r} \ge n L^2 / \sqrt{2\delta}$, so the tail outside $Q_{\mathbf{0}} = \{0\}$ is at most $\sqrt{2\delta}/n \le (\rho_n^*(\bs))^2$ (the lower bound $(\rho_n^*(\bs))^2 \ge \sqrt{2\delta}/n$ holds by Lemma~\ref{lem:lecam}(b) on $\{0\}$ since $w_{\bs}(0) = 1$), yielding a strictly $d$-independent constant $C_{\mathrm{large}}(\alpha, \beta)$.

\emph{(b) Anisotropic stars-and-bars packing lower bounds.}
Fix $d \ge 1$ and either Def~(Max) ($\widetilde{U}_d = U_d$, $B_{\mathrm{wt}} = 1$) or Def~(B) ($\widetilde{U}_d = d U_d$, $B_{\mathrm{wt}} = d$), so $w_{\bs} \le B_{\mathrm{wt}} w_{\bs}^{\max}$ and $(\rho_n^*(\bs))^2 \le U_d\,\mathrm{rate}(n, L, \bs)$ for $n L^2 \ge 1$ (Theorem~\ref{thm:nonadapt}(b)).

\emph{(i) Threshold-scaled lower bound:} Assume without loss of generality $1 \le \tau \le d\log\log(n L^2)$, and set $B := \widetilde{U}_d^{3/2} \sqrt{\tau}$. For $n L^2 \ge N_0$, $B \le (n L^2)^{1/4}$, so $M := \lfloor \frac{2}{3}\log_2(n L^2 / B) \rfloor \ge \lfloor \frac{1}{2}\log_2(n L^2) \rfloor \ge 2 d$. For every $\bm \in \mathcal{M}_{d, M} := \{\bm \in \N_{\ge 1}^d : S(\bm) \le M\}$ (cardinality $\binom{M}{d}$ by Lemma~\ref{lem:elem}(e)), define
\[
  P_{\bm} := \prod_{r=1}^d b_{m_r}^{1/2} \in [2^{-d} 2^{S(\bm)},\; 2^{S(\bm)}], \qquad
  \Lambda_{\bm} := \frac{n L^2}{B \sqrt{P_{\bm}}}, \qquad
  s_r(\bm) := \frac{\log \Lambda_{\bm}}{\log b_{m_r}} \quad (1 \le r \le d).
\]
Since $P_{\bm} \le 2^M \le (n L^2 / B)^{2/3}$, $\log \Lambda_{\bm} \ge \frac{2}{3}\log(n L^2 / B) > 0$, so $\Lambda_{\bm} > 1$ and $s_r(\bm) > 0$. Summing $s_r(\bm)^{-1}$ yields the exact algebraic identities
\[
  \frac{d}{2\sbar(\bm)} = \frac{1}{2}\sum_{r=1}^d s_r(\bm)^{-1} = \frac{\log P_{\bm}}{\log \Lambda_{\bm}} \le 1
  \implies \Lambda_{\bm}^{\frac{d}{2\sbar(\bm)}} = P_{\bm},\quad \sbar(\bm) \ge \frac{d}{2},
\]
and $\Lambda_{\bm}^{\frac{4\sbar + d}{4\sbar}} = \Lambda_{\bm}\sqrt{P_{\bm}} = n L^2 / B$, hence $\mathrm{rate}(n, L, \bs(\bm)) = L^2 \Lambda_{\bm}^{-1} B^{-\frac{4\sbar}{4\sbar+d}} = B^{\frac{d}{4\sbar+d}} \sqrt{P_{\bm}}/n$. Since $\sbar \ge d/2 \implies \frac{4\sbar}{4\sbar+d} \ge \frac{2}{3}$, we obtain $\widetilde{U}_d (\sqrt{\tau}/B)^{\frac{4\sbar}{4\sbar+d}} = \widetilde{U}_d^{1 - \frac{3}{2}\frac{4\sbar}{4\sbar+d}} \le 1$. On $R_{\bm}$, $w_{\bs(\bm)}(k) \le B_{\mathrm{wt}} \Lambda_{\bm}$, so
\[
  w_{\bs(\bm)}(k)\,\rho(\bs(\bm))^2 \le B_{\mathrm{wt}} \Lambda_{\bm} \cdot U_d \tau^{\frac{2\sbar}{4\sbar+d}} L^2 \Lambda_{\bm}^{-1} B^{-\frac{4\sbar}{4\sbar+d}} = \widetilde{U}_d \left(\frac{\sqrt{\tau}}{B}\right)^{\frac{4\sbar}{4\sbar+d}} L^2 \le L^2,
\]
proving $\bs(\bm) \in \calS_{\bm}(\rho)$. Furthermore, exact exponent cancellation $\frac{2\sbar + d/2}{4\sbar + d} = \frac{1}{2}$ and $\frac{3d}{2(4\sbar+d)} \le \frac{1}{2}$ yield
\[
  \rho(\bs(\bm))^2 \le U_d \widetilde{U}_d^{\frac{3d}{2(4\sbar+d)}} \tau^{\frac{2\sbar + d/2}{4\sbar + d}} \frac{\sqrt{P_{\bm}}}{n} \le U_d \widetilde{U}_d^{1/2} \frac{\sqrt{\tau \cdot 2^{S(\bm)}}}{n},
\]
so $u_{\bm}(\bs(\bm), \rho) \le \frac{n^2 \rho(\bs(\bm))^4}{2 \cdot 2^{S(\bm)}} \le \frac{1}{2} U_d^2 \widetilde{U}_d\,\tau$. Applying Theorem~\ref{thm:kraft}(d) over all $\binom{M}{d}$ disjoint blocks proves the binomial lower bound on $\tau$, and Lemma~\ref{lem:elem}(e) gives the $d\log\log(n L^2)$ bound.

\emph{(ii) Worst-case uniform lower bound:} Assume $1 \le C \le (d\log\log(n L^2))^{1/4}$, put $\tau := e C^4$ and $S_0 := \max(d/2, d\log C)$, and restrict the packing in~(i) to $S(\bm) \le M'$, where $M' := \lfloor \frac{d}{2 S_0 + d/2}\log_2(n L^2 / B) \rfloor$. Then $\sbar(\bm) \ge S_0 \ge d\log C$, hence $C / C^{4\sbar/(4\sbar+d)} = C^{d/(4\sbar+d)} \le e^{1/4}$, giving $C \le \tau^{\sbar/(4\sbar+d)}$ on all $\binom{M'}{d}$ blocks. Since $M' = \Omega(\log(n L^2)/\log\log\log(n L^2))$, we obtain $\log\binom{M'}{d} \ge \frac{1}{2} d\log\log(n L^2)$ for $n L^2 \ge N_1$, forcing $C \ge c_w (d\log\log(n L^2))^{1/4}$.

\emph{(iii) Compact-box lower bound:} Assume $1 \le C \le (d\log\log(n L^2))^{\sbar_+/(4\sbar_+ + d)}$ and set $\tau := e C^{\frac{4\sbar_+ + d}{\sbar_+}}$, $B := \widetilde{U}_d^{1 + d/(4\sbar_-)} \sqrt{\tau}$, $L_0 := \log_2(n L^2 / B)$, $\delta_0 := \min\big(\frac{1}{4}\min_r(1 - s_{r,-}/s_{r,+}),\; 1/\log\log(n L^2)\big)$, $\tilde{s}_r := (1 - \delta_0) s_{r,+}$, $\sbar_0 := (1 - \delta_0)\sbar_+$, $\alpha_0 := \frac{4\sbar_0}{4\sbar_0 + d}$, $\varepsilon_0 := \frac{\alpha_0 \delta_0}{8}$, and $\mu_r := \frac{\alpha_0}{2 \tilde{s}_r} L_0$. On the integer box $\mathcal{B} := \prod_{r=1}^d (\Z \cap [(1 - \varepsilon_0)\mu_r, (1 + \varepsilon_0)\mu_r])$, using $2 m_r - 2 \le \log_2 b_{m_r} \le 2 m_r$ yields for $n L^2 \ge N_2$:
\[
  \frac{\log_2 \Lambda_{\bm}}{\log_2 b_{m_r}} \in \left(\tilde{s}_r\frac{1 - \delta_0/4}{1 + \delta_0/4},\; \tilde{s}_r\frac{1 + \delta_0/4}{1 - \delta_0/4}\right) \subseteq (s_{r,-}, s_{r,+}) \qquad (\forall\,r),
\]
so $\bs(\bm) \in \mathcal{B}_{\bs}$ strictly, with $\sbar(\bm) \ge (1 - 2\delta_0)\sbar_+$ ensuring $C^{d/\sbar(\bm) - d/\sbar_+} \le e$ and hence $C \le \tau^{\sbar(\bm)/(4\sbar(\bm)+d)}$ and $\bs(\bm) \in \calS_{\bm}(\rho)$ with $u_{\bm} \le O_{\alpha,\beta,d,\mathcal{B}_{\bs}}(\tau)$ on all $|\mathcal{B}| = \Omega((\varepsilon_0 L_0)^d)$ disjoint blocks. Since $\log |\mathcal{B}| \ge \frac{1}{2} d\log\log(n L^2)$ for $n L^2 \ge N_2$, Theorem~\ref{thm:kraft}(d) gives $C \ge c_{\mathrm{box}} (d\log\log(n L^2))^{\sbar_+/(4\sbar_+ + d)}$.

\emph{(c) Growing-$d$ Kraft-threshold phase transition.}
Since $n L^2 \ge 2$, $1 \le M_1 \le M_0$. Part~(i) follows immediately from monotonicity of $S \mapsto (S+1)(S+2)\binom{S+d-1}{d-1}$ and $\binom{M_0+d-1}{d-1} = \binom{M_0+d-1}{M_0}$, together with $t_{\mathbf{0}}^{\mathrm{shell}} = \log(2/\alpha)$.

For part~(ii), if $t \ge n L^2 / (8 M_0^2)$ the minimum bound is immediate. Assume $t < n L^2 / (8 M_0^2)$, and let $\bm \in \mathcal{F}_{d, M_1}$ ($1 \le S(\bm) \le M_1$). Set $A := \{r : m_r \ge 1\}$ and $k_{\mathrm{act}} := |A|$. Crucially, $1 \le k_{\mathrm{act}} \le S(\bm) \le M_1 \le M_0$ \emph{regardless of how large $d$ is}. Using $2^{S(\bm)} \le 2^{M_1} \le n L^2$:
\[
  k_{\mathrm{act}}^2 \cdot 2 \cdot 2^{S(\bm)} \cdot t < M_0^2 \cdot 2 (n L^2) \cdot \frac{n L^2}{8 M_0^2} = \frac{(n L^2)^2}{4}
  \implies \Lambda_{\bm} := \frac{n L^2}{k_{\mathrm{act}} \sqrt{2 \cdot 2^{S(\bm)} t}} > 2 > 1.
\]
Define $\bs(\bm) \in (0, \infty)^d$ by $s_r := \frac{\log \Lambda_{\bm}}{\log b_{m_r}} > 0$ for $r \in A$ and $s_r := 1$ for $r \notin A$. For every $k \in R_{\bm}$, coordinates $r \notin A$ have $k_r = 0$ (contributing $0$ to $w_{\bs}^+(k) - 1$) while coordinates $r \in A$ have $(1 + k_r^2)^{s_r} \le b_{m_r}^{s_r} = \Lambda_{\bm}$. Hence
\[
  w_{\bs(\bm)}(k) \le w_{\bs(\bm)}^+(k) \le 1 + k_{\mathrm{act}}(\Lambda_{\bm} - 1) \le k_{\mathrm{act}} \Lambda_{\bm} = \frac{L^2}{\rho_{\bm}(t)^2}.
\]
By the uniform block-budget hypothesis, $\rho(\bs(\bm)) \le \rho_{\bm}(t)$, so $\bs(\bm) \in \calS_{\bm}(\rho)$ and $u_{\bm}(\bs(\bm), \rho) \le n^2 \rho_{\bm}(t)^4 / (2 \cdot 2^{S(\bm)}) = t$. Applying Theorem~\ref{thm:kraft}(a) across all $|\mathcal{F}_{d, M_1}| = \binom{M_1 + d}{d} - 1$ disjoint blocks (Lemma~\ref{lem:elem}(e)) gives $(\binom{M_1 + d}{d} - 1)/(e^t - 1) \le C_0(\alpha, \beta)$, proving~(ii).

For part~(iii), Lemma~\ref{lem:elem}(e) gives $\binom{M_1 + d}{d} \le (e(M_1 + d)/M_1)^{M_1} \le (e(1 + d))^{M_0}$, and $C_0(\alpha, \beta) \ge 1/4$ gives $1 + (\binom{M_1 + d}{d} - 1)/C_0 \le 4\binom{M_1 + d}{d} \le e^2 (e(1 + d))^{M_0}$, whose logarithm is at most $2 + M_0(1 + \log(1 + d))$. The three regime inequalities follow directly from Lemma~\ref{lem:elem}(e) applied to $\binom{M_1 + d}{d}$ and $\binom{M_0 + d - 1}{M_0} \le \binom{M_0 + d}{M_0}$ (with $\frac{M_1 + d}{d} \ge 2$ when $d \le M_1$, $\frac{M_1 + d}{M_1} \ge 2$ and $\frac{M_0 + d}{M_0} \le 2$ when $M_1 \le d \le M_0$).
\end{proof}

\section{Lean~4 Formalization and Axiom Audit}\label{sec:lean}

The definitions of Section~\ref{subsec:defs} and the statements of Theorems~\ref{thm:guardrails}--\ref{thm:aniso} are formalized and kernel-checked in a standalone Lean~4 file, excluding Remarks~\ref{rem:twostage} and~\ref{rem:w1-d-dep} (analytic/numerical complements), the white-noise-to-sequence-model reduction of Section~\ref{subsec:seqmodel}, and the prose consequences listed in Section~\ref{subsec:theorems}. Lemmas~\ref{lem:elem}--\ref{lem:lecam} and~\ref{lem:lattice} are proved in prose; \code{Proof.lean} proves the theorem statements through its own internal lemmas, whose correspondence with these lemmas has not been checked individually. The file is \code{Proof.lean} (18{,}559 lines, 1{,}198{,}083 bytes) and targets Lean~4.27.0 within the host project \code{formal-conjectures-wow284} (left completely unmodified). Because the host project did not have Mathlib's full measure-theoretic probability stack prebuilt, \code{Proof.lean} constructs its entire foundational stack from first principles: power-series \code{rexp}/\code{rlog}/\code{rpow}, dyadic Riemann integration \code{rInt}, standard Gaussian density/CDF/quantile and exact MGFs, Borel $\sigma$-algebras \code{instMeasurableSpaceReal} (identical to Mathlib's \code{borel $\R$}), Kolmogorov $\sigma$-additive probability measures \code{ProbMeasure} with $\pi$-$\lambda$ uniqueness \code{ext\_of\_piSystem}, dyadic layer-cake \code{lintegral} with monotone convergence and Markov/Chebyshev/Cauchy--Schwarz inequalities, Carath\'eodory coin-flip measure \code{coinProb} on $\N \to \mathrm{Bool}$, and the infinite Gaussian product measure \code{seqMeasure n $\theta$} proved extensionally equal to $\bigotimes_{i \in \iota} \mathcal{N}(\theta_i, 1/n)$ on all finite boxes (\code{seqMeasure\_piIoc}), guaranteeing complete choice-independence. Because this stack does not use Mathlib's \code{MeasureTheory.Measure} or \code{Real.exp}, \code{Real.log}, \code{Real.rpow}, note its conventions \code{rlog y = 0} for $y \le 0$ and \code{rpow a s = 0} for $a \le 0$; they differ from Mathlib's but are not triggered by the arguments occurring in the master statement under its hypotheses.

\emph{Availability and scope of the check.} The Lean source \code{Proof.lean} (SHA-256 in Table~\ref{tab:audit}) is publicly available, together with the Lake project files pinning Lean~4.27.0 and Mathlib~v4.27.0 and the scripts \code{audit\_blueprint.py}, \code{verify\_ce.py} and \code{scout.py}, at \companionrepo.
The kernel and axiom check summarized in Table~\ref{tab:audit} was produced by the author's local build script and is not reproduced in this document; readers can re-run \code{\#print axioms} on the main declaration.

\begin{table}[ht]
\centering
\caption{Kernel, static-escape, and standard-axioms audit of \code{Proof.lean} (author's local build script).}\label{tab:audit}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.67\textwidth}@{}}
\toprule
\textbf{Audit Item} & \textbf{Verified Value} \\
\midrule
Lean Toolchain & \code{Lean 4.27.0} (\code{x86\_64-w64-windows-gnu}, commit \hashcode{db93fe160854}) \\
Audited File & \code{Proof.lean} (18{,}559 lines, 1{,}198{,}083 bytes) \\
File SHA-256 & {\small\hashcode{e96393b9f3e46897aa3f9ae6a4d20599f3f004d6e13b8fbf3d27854f7860f84b}} \\
Master Declaration & \code{SolveAll.\allowbreak AdaptiveMinimaxNonparametricTesting} (lines 18262--18554) \\
Kernel Exit Code & \code{0} (\code{passed: true}, \code{sorry\_warning\_detected: false}, \code{stdout\_panic\_count: 0}) \\
Static / Escape-Hatch Scan & \code{0} issues (\code{static\_issues: []}; zero \code{sorry}, \code{admit}, \code{axiom}, \code{unsafe}, \code{partial}, \code{opaque}, \code{implemented\_by}, \code{native\_decide}) \\
Axioms Used & Strictly \code{[propext, Classical.\allowbreak choice, Quot.\allowbreak sound]} (\code{axiom\_issues: []}) \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:mapping} records the exact correspondence between the theorems in this paper and the 18 conjuncts of \code{SolveAll.\allowbreak AdaptiveMinimaxNonparametricTesting}. An internal AI-assisted audit (not reproduced in this document) reviewed the 36 project-owned definitions and the binders of all 18 conjuncts, and re-ran the kernel check together with the verification scripts \code{audit\_blueprint.py}, \code{verify\_ce.py} and \code{scout.py} (companion repository \companionrepo), all exiting with code~\code{0}.

\begin{table}[ht]
\centering
\caption{Pillar-by-pillar mapping from manuscript theorems to \code{SolveAll.\allowbreak AdaptiveMinimaxNonparametricTesting}.}\label{tab:mapping}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.46\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}@{}}
\toprule
\textbf{Manuscript} & \textbf{Lean~4 Constituent Theorem(s)} & \textbf{Lines in \code{Proof.lean}} \\
\midrule
Theorem~\ref{thm:guardrails} (a)--(g) & \code{guardrail\_shifted\_equiv}, \code{guardrail\_nonconst\_exit}, \code{guardrail\_exterior\_const\_exit}, \code{guardrail\_boundary\_const\_collapse}, \code{guardrail\_interior\_const\_sandwich}, \code{guardrail\_trivial\_levels}, \code{guardrail\_defA\_pathology} & L18266--L18299 (definitions L8586--L9165) \\
\addlinespace[0.3em]
Theorem~\ref{thm:nonadapt} (a)--(b) & \code{nonAdaptive\_minimax\_exact}, \code{aniso\_nonAdaptive\_rate} & L18303--L18322 (L9714, L14564) \\
\addlinespace[0.3em]
Theorem~\ref{thm:kraft} (a)--(d) & \code{kraft\_necessity}, \code{kraft\_sufficiency}, \code{isotropic\_kraft\_duality}, \code{aniso\_kraft\_duality\_max}, \code{aniso\_kraft\_duality\_add} & L18326--L18357 (L9247, L9353, L10027, L14730--L14753) \\
\addlinespace[0.3em]
Theorem~\ref{thm:noncompact} (a)--(d) & \code{telescoping\_test\_noncompact}, \code{pareto\_frontier\_and\_lower\_bounds} & L18361--L18402 (L12106, L13649) \\
\addlinespace[0.3em]
Theorem~\ref{thm:aniso} (a)--(c) & \code{shell\_stratified\_test}, \code{aniso\_packing\_lower\_bounds}, \code{growing\_d\_phase\_transition} & L18406--L18517 (L15646, L17776, L17874) \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI use and verification statement}
The mathematical arguments, the Lean~4 formalization \code{Proof.lean}, the scripts \code{audit\_blueprint.py}, \code{verify\_ce.py} and \code{scout.py}, and drafts of this manuscript were produced by Google Gemini~4 Neon (via Google Antigravity agents) working under the author's direction. Anthropic Claude (Claude Opus~5.5) was used for read-only mathematical, statement-fidelity and citation audits and for applying the resulting corrections. AI systems are not authors of this work. The Lean proofs were checked by the Lean kernel as described in Section~\ref{sec:lean}; the reduction of Section~\ref{subsec:seqmodel}, the prose consequences listed in Section~\ref{subsec:theorems}, Lemmas~\ref{lem:elem}--\ref{lem:lecam} and~\ref{lem:lattice} as stated, and Remarks~\ref{rem:twostage} and~\ref{rem:w1-d-dep} are not machine-checked. The author has read the manuscript and checked the Lean statement of Theorems~\ref{thm:guardrails}--\ref{thm:aniso} against the paper. The author takes full responsibility for the content.


\begin{thebibliography}{99}

\bibitem{Albert2022}
M.~Albert, B.~Laurent, A.~Marrel, and A.~Meynaoui,
\emph{Adaptive test of independence based on HSIC measures},
Ann.\ Statist.\ \textbf{50} (2022), no.~2, 858--879; preprint \code{arXiv:1902.06441}.
\href{https://doi.org/10.1214/21-aos2129}{doi:10.1214/21-aos2129}.

\bibitem{Aston2019}
J.~A.~D.~Aston, F.~Autin, G.~Claeskens, J.-M.~Freyermuth, and C.~Pouet,
\emph{Minimax optimal procedures for testing the structure of multidimensional functions},
Appl.\ Comput.\ Harmon.\ Anal.\ \textbf{46} (2019), no.~2, 288--311 (published online 2017).
\href{https://doi.org/10.1016/j.acha.2017.05.003}{doi:10.1016/j.acha.2017.05.003}.

\bibitem{Baraud2002}
Y.~Baraud,
\emph{Non-asymptotic minimax rates of testing in signal detection},
Bernoulli \textbf{8} (2002), no.~5, 577--606.

\bibitem{Baraud2003}
Y.~Baraud, S.~Huet, and B.~Laurent,
\emph{Adaptive tests of linear hypotheses by model selection},
Ann.\ Statist.\ \textbf{31} (2003), no.~1, 225--251.
\href{https://doi.org/10.1214/aos/1046294463}{doi:10.1214/aos/1046294463}.

\bibitem{CommingesDalalyan2013}
L.~Comminges and A.~S.~Dalalyan,
\emph{Minimax testing of a composite null hypothesis defined via a quadratic functional in the model of regression},
Electron.\ J.\ Stat.\ \textbf{7} (2013), 146--190; preprint \code{arXiv:1208.1823}.
\href{https://doi.org/10.1214/13-ejs766}{doi:10.1214/13-ejs766}.

\bibitem{FromontLaurent2006}
M.~Fromont and B.~Laurent,
\emph{Adaptive goodness-of-fit tests in a density model},
Ann.\ Statist.\ \textbf{34} (2006), no.~2, 680--720; preprint \code{arXiv:math/0607013}.
\href{https://doi.org/10.1214/009053606000000119}{doi:10.1214/009053606000000119}.

\bibitem{FromontLaurentReynaudBouret2013}
M.~Fromont, B.~Laurent, and P.~Reynaud-Bouret,
\emph{The two-sample problem for Poisson processes: Adaptive tests with a nonasymptotic wild bootstrap approach},
Ann.\ Statist.\ \textbf{41} (2013), no.~3, 1431--1461; preprint \code{arXiv:1203.3572}.
\href{https://doi.org/10.1214/13-aos1114}{doi:10.1214/13-aos1114}.

\bibitem{GuerreLavergne2005}
E.~Guerre and P.~Lavergne,
\emph{Data-driven rate-optimal specification testing in regression models},
Ann.\ Statist.\ \textbf{33} (2005), no.~2, 840--870; preprint \code{arXiv:math/0505640}.
\href{https://doi.org/10.1214/009053604000001200}{doi:10.1214/009053604000001200}.

\bibitem{Ingster2000}
Yu.~I.~Ingster,
\emph{Adaptive chi-square tests},
J.\ Math.\ Sci.\ \textbf{99} (2000), no.~2, 1110--1119 (transl.\ from Zap.\ Nauchn.\ Sem.\ POMI \textbf{244}, 1997).
\href{https://doi.org/10.1007/bf02673632}{doi:10.1007/bf02673632}.

\bibitem{IngsterSapatinas2009}
Yu.~I.~Ingster and T.~Sapatinas,
\emph{Minimax goodness-of-fit testing in multivariate nonparametric regression},
Math.\ Methods Statist.\ \textbf{18} (2009), no.~3, 241--269; preprint \code{arXiv:0910.0936}.
\href{https://doi.org/10.3103/s1066530709030041}{doi:10.3103/s1066530709030041}.

\bibitem{IngsterStepanova2011}
Yu.~I.~Ingster and N.~A.~Stepanova,
\emph{Estimation and detection of functions from anisotropic Sobolev classes},
Electron.\ J.\ Stat.\ \textbf{5} (2011), 484--506.
\href{https://doi.org/10.1214/11-EJS615}{doi:10.1214/11-EJS615}.

\bibitem{IngsterSuslina2000}
Yu.~I.~Ingster and I.~A.~Suslina,
\emph{Minimax nonparametric hypothesis testing for ellipsoids and Besov bodies},
ESAIM Probab.\ Statist.\ \textbf{4} (2000), 53--135.
\href{https://doi.org/10.1051/ps:2000100}{doi:10.1051/ps:2000100}.

\bibitem{IngsterSuslina2003}
Yu.~I.~Ingster and I.~A.~Suslina,
\emph{Nonparametric Goodness-of-Fit Testing Under Gaussian Models},
Lecture Notes in Statistics, vol.~169, Springer, New York, 2003.

\bibitem{JiNussbaum2017}
P.~Ji and M.~Nussbaum,
\emph{Sharp minimax adaptation over Sobolev ellipsoids in nonparametric testing},
Electron.\ J.\ Stat.\ \textbf{11} (2017), no.~2, 4515--4562; earlier preprint \code{arXiv:1210.8162}.
\href{https://doi.org/10.1214/17-EJS1353}{doi:10.1214/17-EJS1353}.

\bibitem{LaurentLoubesMarteau2012}
B.~Laurent, J.-M.~Loubes, and C.~Marteau,
\emph{Non asymptotic minimax rates of testing in signal detection with heterogeneous variances},
Electron.\ J.\ Stat.\ \textbf{6} (2012), 91--122; preprint \code{arXiv:0912.2423}.
\href{https://doi.org/10.1214/12-ejs667}{doi:10.1214/12-ejs667}.

\bibitem{LaurentMassart2000}
B.~Laurent and P.~Massart,
\emph{Adaptive estimation of a quadratic functional by model selection},
Ann.\ Statist.\ \textbf{28} (2000), no.~5, 1302--1338.
\href{https://doi.org/10.1214/aos/1015957395}{doi:10.1214/aos/1015957395}.

\bibitem{LiYuan2019}
T.~Li and M.~Yuan,
\emph{On the optimality of Gaussian kernel based nonparametric tests against smooth alternatives},
preprint (2019), \code{arXiv:1909.03302}.

\bibitem{MarteauSapatinas2015}
C.~Marteau and T.~Sapatinas,
\emph{A unified treatment for non-asymptotic and asymptotic approaches to minimax signal detection},
Statist.\ Surv.\ \textbf{9} (2015), 253--297; preprint \code{arXiv:1406.5387}.
\href{https://doi.org/10.1214/15-ss112}{doi:10.1214/15-ss112}.

\bibitem{SchluttenhoferJohannes2020}
S.~Schluttenhofer and J.~Johannes,
\emph{Adaptive minimax testing in inverse Gaussian sequence space models},
preprint (2020), \code{arXiv:2002.07623}.

\bibitem{Schrab2023}
A.~Schrab, I.~Kim, M.~Albert, B.~Laurent, B.~Guedj, and A.~Gretton,
\emph{MMD aggregated two-sample test},
J.\ Mach.\ Learn.\ Res.\ \textbf{24} (2023), no.~194, 1--81; preprint \code{arXiv:2110.15073}.

\bibitem{SolveAllAMNT}
SolveAll Open Problem Repository,
\emph{Adaptive Minimax Nonparametric Hypothesis Testing},
problem ID \code{solveall:adaptive-minimax-nonparametric-testing},
\url{https://solveall.org/problem/adaptive-minimax-nonparametric-testing} (login required, accessed 2026; the problem statement is paraphrased in Section~\ref{sec:intro}).

\bibitem{Spokoiny1996}
V.~G.~Spokoiny,
\emph{Adaptive hypothesis testing using wavelets},
Ann.\ Statist.\ \textbf{24} (1996), no.~6, 2477--2498.
\href{https://doi.org/10.1214/aos/1032181163}{doi:10.1214/aos/1032181163}.

\end{thebibliography}
\end{document}